\documentclass[11pt,letterpaper]{article}
\usepackage[left=1.09in,right=1.09in,top=.97in,bottom=1.02in]{geometry}
\usepackage{amsmath,amsthm,amssymb,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\av}{\operatorname{avg}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Var}{\operatorname{Var}}
\renewcommand{\Re}{\operatorname{Re}}

\hypersetup{pdftitle={The sharp Schr\"odinger Strichartz inequality in three dimensions},pdfauthor={Mark Lewko},bookmarksnumbered=true}
\numberwithin{equation}{section}
\newcommand{\smhead}[1]{\par\medskip\noindent{\itshape #1.}\enspace}
\title{The sharp Schr\"odinger Strichartz inequality in three dimensions}
\author{Mark Lewko}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give a computer-assisted proof of the sharp Strichartz inequality
for the free Schr\"odinger evolution in three dimensions. The norm
from $L^2(\mathbb R^3)$ to $L^{10/3}(\mathbb R\times\mathbb R^3)$ is
$\big[\frac12(\frac35)^{3/2}\big]^{3/10}$, attained by a Gaussian.
The argument combines a plane--line decomposition with quantitative
forms of the sharp inequalities in dimensions one and two. It reduces
the remaining estimates to finite polynomial and matrix inequalities,
which are checked by computer. Uniform estimates cover all higher
Hermite degrees. The paper explains these reductions and the
accompanying Lean development. We expect a substantially simpler
proof to be possible.
\end{abstract}

\section{Introduction}\label{intro}

Let $U(\tau)=e^{i\tau\Delta}$ be the free Schr\"odinger evolution.
We use Lebesgue measure and the Fourier convention
\[
 \widehat f(\xi)=\int_{\R^d}e^{-2\pi iX\cdot\xi}f(X)\dd X,
 \qquad
 \widehat{U(\tau)f}(\xi)=e^{-4\pi^2i\tau|\xi|^2}\widehat f(\xi).
\]
The transform and evolution on $L^2$ are defined by continuity.
Put $p_d=2+4/d$. The Strichartz inequality \cite{strichartz} states that
\begin{equation}\label{general}
 \int_\R\int_{\R^d}|U(\tau)f(X)|^{p_d}\dd X\dd\tau
 \le C_d\|f\|_2^{p_d},
\end{equation}
where $C_d$ denotes the least constant in this integral form.
For the unit Gaussian $G_d(X)=\pi^{-d/4}e^{-|X|^2/2}$,
\[
 |U(\tau)G_d(X)|=(1+4\tau^2)^{-d/4}
 G_d\big(X/\sqrt{1+4\tau^2}\big).
\]
Consequently
\begin{equation}\label{gaussvalue}
 C_d\ge
 \left(\int_\R\frac{\dd\tau}{1+4\tau^2}\right)
 \int_{\R^d}G_d^{p_d}
 =\frac12\left(\frac d{d+2}\right)^{d/2}.
\end{equation}
The Gaussian conjecture asserts equality in \eqref{gaussvalue}.
We prove the three-dimensional case.

\begin{theorem}\label{main}
For every complex-valued $f\in L^2(\R^3)$,
\[
 \int_\R\int_{\R^3}|e^{i\tau\Delta}f(X)|^{10/3}\dd X\dd\tau
 \le \frac12\left(\frac35\right)^{3/2}\|f\|_2^{10/3}.
\]
Equality holds for $f=G_3$. In particular, the constant is sharp.
\end{theorem}

Thus the operator norm is
$\big[\frac12(\frac35)^{3/2}\big]^{3/10}$.
By a Gaussian in dimension $d$ we mean a function
\[
 c\exp(-a|X|^2/2+b\cdot X),\qquad
 a,c\in\C,\quad \Re a>0,\quad c\ne0,\quad b\in\C^d.
\]
The symmetries of \eqref{general} give equality for all these
functions. We establish the sharp constant and Gaussian attainment.
The classification of all maximizers is not included in the
formal statement.

The proof is computer-assisted. The analytic argument reduces several
estimates to explicit polynomial and matrix inequalities. Their
verification, by exact arithmetic or rigorous interval bounds, is
part of the proof. The Lean source is publicly available at
\begin{center}
\url{https://github.com/mrklwk/sharp-strichartz-3d}.
\end{center}
Palomar verification has not yet completed. Appendix~\ref{formal}
identifies the source revision and records the verification status.

In dimensions one and two the critical powers are six and four.
The planar estimate follows by taking equal inputs in the
bilinear inequality of Ozawa and Tsutsumi \cite{OT}.
Foschi \cite{foschi} determined the sharp constants and all
maximizers in both dimensions. Hundertmark and Zharnitsky
\cite{HZ} gave proofs in terms of orthogonal projections, and
showed that Gaussians are critical points in every dimension.
Bennett, Bez, Carbery and Hundertmark \cite{BBCH} obtained the
low-dimensional estimates from heat-flow monotonicity, while
Carneiro \cite{Carneiro} placed them in a family of sharp
weighted inequalities for even powers.

Kunze \cite{Kunze} proved existence of a maximizer in one
dimension, and Shao \cite[Theorem~1.4]{shao} proved it in every
dimension. Gon\c{c}alves \cite[Corollary~2]{Gon} expressed
Gaussian optimality as a contraction estimate for Hermite
polynomials. Gon\c{c}alves and Negro \cite[Theorem~1.2]{GN}
proved a quadratic stability estimate near the Gaussians;
see also the nondegeneracy result of Duyckaerts, Merle and
Roudenko \cite{DMR} in dimensions one and two.
Gon\c{c}alves \cite{GonRad} obtained a quantitative planar estimate
for radial inputs, and Christ \cite{Christ} related near-radiality
of tensor products to proximity to centered Gaussians. The main
difficulty here is to obtain information about a maximizer before
it is known to have substantial overlap with a Gaussian.

The diagonal exponent is essential to the statement. For
comparison, Gon\c{c}alves, Negro and Oliveira e Silva \cite{GNO}
showed that in dimension three Gaussians are not local
maximizers for the admissible mixed norm $L^q_\tau L^r_X$
when $4\sqrt7-6<r\le6$.

\medskip
\noindent\textit{The proof.}
Suppose the sharp constant is larger than the Gaussian value.
By Shao's theorem there is a unit maximizer $f$, which is then
non-Gaussian. A variational calculation at a closest Gaussian gives
\[
 \sup_{\gamma\text{ unit Gaussian}}|\langle f,\gamma\rangle|^2
 <\frac{191}{1000}.
\]
We obtain a contradiction by proving that $f$ has overlap above
this threshold. The value $191/1000$ is chosen to make the estimates
below compatible.

For a unit vector $\omega$, write $X=x+y\omega$ with
$x\in\omega^\perp$, and take a Schmidt expansion
\[
 f(x+y\omega)=\sum_j\sqrt{\lambda_j}\,g_j(x)v_j(y),
 \qquad \sum_j\lambda_j=1.
\]
The two systems are orthonormal and the coefficients are
nonincreasing. Choose $\omega$ to maximize
$P(\omega)=\sum_j\lambda_j^2$. Interchanging the coordinates
in direction $\nu$ in two copies of $f$ has inner product
$P(\nu)$ with $f\otimes f$. Averaging over
$\nu\perp\omega$ gives the planar projection formula:
\begin{equation}\label{keyintro}
 4\int_\R\int_{\omega^\perp}
 \left(\sum_j\lambda_j
 |e^{i\tau\Delta_{\omega^\perp}}g_j(x)|^2\right)^2
 \dd x\dd\tau
 =\av_{\nu\perp\omega}P(\nu)\le\sum_j\lambda_j^2.
\end{equation}
Here $\av$ denotes normalized circular average. This identity is
the reason for the choice of splitting. Testing the equation for
$f$ against Schmidt terms first gives $\lambda_1>.543$; a weighted
test then gives $\lambda_1>19/25$.

Write the leading product as $g\otimes v$. Its remainder is
orthogonal to $g$ in the plane and to $v$ on the line. We use
both conditions to estimate the cross term in a quadratic
form obtained from the variational equation. Quantitative
lower-dimensional inequalities then control the two factors.
For planar stability, two weighted projection estimates cancel
an uncontrolled quadratic term and force the deficit to decrease
throughout the intermediate range of Gaussian overlaps.

The closest Gaussians to $g$ and $v$ may have different complex
widths. If the widths are close, their product yields the required
three-dimensional overlap. If they are separated, we use different
weights on two complementary arcs of time. When the planar deficit
is large, a further test replaces the line factor by its closest
Gaussian. These estimates cover all cases.

We believe that Theorem~\ref{main} should admit a substantially
simpler proof, and encourage others to look for one. In particular,
the planar stability argument and the comparison of Gaussian widths
seem natural places to seek a direct analytic replacement for the
finite calculations. Such a proof would also help explain whether
the method can be extended to higher dimensions.

Sections~\ref{sec:basic}--\ref{sec:finish} give this global
argument, assuming three estimates stated in
Section~\ref{sec:basic}. Their proofs occupy
Sections~\ref{sec:ga}--\ref{sec:mix}.
Appendix~\ref{checks} specifies the finite certificates and
the parameter comparisons. Every infinite range of Hermite
degrees is covered by a uniform estimate.
Appendix~\ref{formal} explains how the argument is implemented
in Lean, using compact regularizations in place of Shao's
existence theorem. Appendix~\ref{higher} records two obstructions
to extending this method to higher dimensions.

There is also a consequence for the sphere. For
$F\in L^2(S^3,d\sigma)$, where $\sigma$ is surface measure, put
\[
 \mathcal EF(x)=(2\pi)^{-2}\int_{S^3}
 e^{ix\cdot\omega}F(\omega)\dd\sigma(\omega).
\]
\begin{corollary}\label{sphere}
The norm of $\mathcal E:L^2(S^3)\to L^{10/3}(\R^4)$ is attained.
Every normalized maximizing sequence has a subsequence which
converges in $L^2(S^3)$ after multiplication by suitable
functions $e^{-ix_k\cdot\omega}$, $x_k\in\R^4$.
\end{corollary}
\begin{proof}
By Frank, Lieb and Sabin \cite[Proposition~1.3 and Theorem~1.1]{FLS},
these conclusions follow if a Gaussian maximizes
\eqref{general} in dimension three. Their evolution is
$e^{i\tau\Delta/2}$, so their constant is
$\mathcal S_3=2(2\pi)^{-5/3}C_3$. Apply Theorem~\ref{main}
and \eqref{gaussvalue}.
\end{proof}

\medskip
\noindent\textit{Acknowledgments and AI usage.}
The results of this paper were obtained in the course of extensive
discussions with OpenAI's ChatGPT. I used ChatGPT and Codex throughout
the search for the proof. Their contributions included finding and
developing the arguments, formulating auxiliary inequalities,
constructing and checking finite certificates, and writing and
revising the Lean formalization. They also assisted with the
literature review and the exposition.

\section{The variational equation}\label{sec:basic}
Throughout Sections~\ref{sec:basic}--\ref{sec:mix} we use the fixed
spatial exponent $p=10/3$ also for the factors on the line and
the plane. All terminating decimals in the paper denote exact rational
numbers. Inner products are linear in the first variable. Put
$J_d=\int G_d^p=\pi^{-d/3}(3/5)^{d/2}$. Write $J=J_3$.
We use an evolution which fixes the standard Gaussian. Define
\[
 h_\theta=\exp(-i\theta(-\Delta+|X|^2-d)/2)h .
\]
Unless specified, integrals of evolved inputs use spatial Lebesgue
measure and angular probability measure $\dd\theta/(2\pi)$ on a
full period. We often suppress the subscript $\theta$.
For $2\tau=\tan\theta$, $|\theta|<\pi/2$, the lens identity is
\[
 |e^{i\tau\Delta}h(X)|=(\cos\theta)^{d/2}
 |h_\theta(X\cos\theta)|.
\]
It follows by substitution in the evolution equation, inserting
the phase $\exp(i|X|^2\sin\theta\cos\theta/2-id\theta/2)$.
The change by $\pi$ in angle is reflection. Thus the free integral
of Theorem~\ref{main} is $(\pi J/2)F(f)$, where
\[
 F(f)=J^{-1}\int |f_\theta|^p,\qquad K=\sup_{\|f\|_2=1}F(f)\ge1 .
\]
The value at $G_3$ is one. Translation, modulation, phase, dilation
and oscillator evolution preserve the functional and generate all
unit Gaussians from $G_3$. For example, in free coordinates
evolution adds $2i\tau$ to the reciprocal of the width. Together
with dilations this gives every width with positive real part.
Translation and modulation give the linear term.

Suppose for a contradiction that $K>1$. By Shao's existence
theorem \cite[Theorem~1.4]{shao} there is a unit maximizer $f$,
which must then be non-Gaussian. We fix such an $f$.
Differentiating on the sphere in the real and imaginary directions gives
\begin{equation}\label{eq:euler}
 J^{-1}\int |f|^{4/3}\overline f h=K\ip h f.
\end{equation}
We need a quadratic estimate with weight depending only on a test
function $h$. The equation \eqref{eq:euler} cancels the linear term
in the following inequality.

\begin{lemma}\label{signedlemma}
For $a>0$, $\beta\ge0$ put
$T(y)=y^{4/3}-2ay^{7/3}+(a^2+\beta)y^{10/3}$.
Assume $T'(1)>0$ and $T$ lies above its tangent at one on $[0,\infty)$.
For $h$ unit and $\sqrt W f=h+\rho$, $\rho\perp h$, we have
\begin{equation}\label{eq:signed}
 K W^{1/3}T(1)\le J^{-1}\int |h|^{4/3}|(1-aW)h+\rho|^2
                       +\beta W^2 F(h).
\end{equation}
\end{lemma}
\begin{proof}
Since $a>0$ we have $|z|^{4/3}|1-az|^2+\beta |z|^p\ge T(|z|)
\ge T(1)+T'(1)(\Re z-1)$. Take $z=\sqrt W h/f$ where $f\ne0$
and integrate against $|f|^p/J$. The linear term vanishes by
\eqref{eq:euler}. Extend the nonnegative terms to the zero set and
multiply by $W^{1/3}$.
\end{proof}

Taking $a=\beta=0$ in the same proof would give
$KW^{1/3}\le J^{-1}\int|h|^{4/3}|h+\rho|^2$.
Allowing $a>0$ reduces the coefficient of the cross term.
The cost is the last term in \eqref{eq:signed}, for which we
will have an independent bound.

\smhead{Even moments}
We use the projection formula of Hundertmark and Zharnitsky
\cite{HZ} for the low-dimensional inequalities of Foschi \cite{foschi}.
For two planar or three line inputs $h_i$, let $\Pi$ project their
tensor product onto functions of the sum and sum of squared lengths,
by averaging rotations of the relative coordinate. Then
\begin{equation}\label{eq:cross}
 c\int\prod_i |(h_i)_\theta|^2=\left\|\Pi\left(\bigotimes_i h_i\right)\right\|_2^2,
 \qquad c=2\pi\ \text{or}\ \pi\sqrt3 ,
\end{equation}
respectively. Indeed in free coordinates, Plancherel applied to the
product fixes the sum of the frequencies and their total squared
length. The relative space has dimension two, so polar measure is
constant in the squared radius and the angular integral is the
circle average. More precisely, in orthogonal center and
relative coordinates $(S,r)$ the two constraints fix $S$ and
$|r|^2$. Writing $r=\sqrt u\,\omega$ gives
$\dd r=\tfrac12\dd u\dd\sigma(\omega)$, so Plancherel gives a
constant times the squared norm of the average over $\omega$. Fourier transformation commutes with the rotations.
The lens identity cancels the scale factors, and testing on the Gaussians
fixes the constants. This proves the formula first for Schwartz inputs,
then by density. More explicitly, in the two cases the free
integrals are $1/4$ and $1/(2\sqrt3)$ times the squared projected
norms. The change of variables multiplies the angular integrals
by $\pi/2$. The projection has symmetric range. In particular,
for unit inputs two orthogonal factors give at most $1/2$ on the
plane, and two equal factors with an orthogonal third at most $1/3$
on the line.

Write $m_d(h)=\max_\gamma|\ip h\gamma|^2$ over all unit Gaussians
in dimension $d$. We call $m_d(h)$ the squared Gaussian overlap
when $h$ is a unit vector. It is positive, since modulations of the
ground state $G_d$ alone have dense span by uniqueness of the
Fourier transform. A closest Gaussian exists by the weak convergence to zero proved at the beginning of Section~\ref{sec:ga}. By symmetry put it at $G_d$ and choose phase
so the ground coefficient is positive. Varying the translation,
modulation and real and imaginary parts of the width shows that the degree-one and
radial degree-two Hermite coefficients vanish. In particular, on the
line the remainder starts in degree three.

The argument uses the following three estimates, proved in
Sections~\ref{sec:ga}--\ref{sec:mix}. They are independent of the
choice of splitting.

\begin{proposition}\label{gaussian}
If $f$ is a non-Gaussian unit maximizer, then $m_3(f)<.191$ and in every
orthogonal plane--line splitting
\[
 T:=\sup_{\alpha,w}|\ip f{\alpha\otimes w}|^2<.639 ,
\]
where $\alpha$ is a unit planar Gaussian and $w$ is any unit line input.
\end{proposition}

\begin{proposition}\label{planar}
For a planar unit vector $g$, write $m=m_2(g)$ and
$D=D(g)=1-2\pi\int|g_\theta|^4$. Then
\[
 D<d:=\frac{29}{200}\quad\Longrightarrow\quad
 m>.67,\qquad D\ge\frac{29}{66}(1-m).
\]
\end{proposition}

For a planar unit input $a$ put
$\mathcal J(a)=\E_\theta(\|a_\theta\|_p/\|G_2\|_p)^5$.
Spatial interpolation between $2$ and $4$ gives
\begin{equation}\label{eq:inter}
 \mathcal J(a)\le\sqrt{125/108}\,(1-D(a))\le k(1-D(a)),
 \qquad k=1.076 .
\end{equation}
In fact $\|a_\theta\|_p^5\le\|a_\theta\|_2\|a_\theta\|_4^4$.
The use of the fifth power here allows the same time integral
to measure the line factor. For $a=v\otimes v$ the expression is
$1-\delta$, where
$\delta=1-\E_\theta(\|v_\theta\|_p/\|G_1\|_p)^{10}$.
The following estimate provides the gain in this mixed norm
when the line factor moves away from the Gaussians.
\begin{proposition}\label{line}
For a unit input $v$ on the line put $u=1-m_1(v)$ and $V=1-\pi\sqrt3\int |v|^6$. Then
\begin{equation}\label{eq:lineV}
 V\ge\min(.104,2u/3),
\end{equation}
\begin{equation}\label{eq:mixed}
 \delta\ge
 \begin{cases}
 \max\{.46u,b(u)\},& 0\le u\le.156,\\
 .05,&u\ge.156,
 \end{cases}
 \qquad b(u)=\min\{.95u,.014+.455u,.024+.25u\}.
\end{equation}
At $.156$ both bounds hold.
\end{proposition}

\section{The leading product}\label{sec:product}
We derive a quadratic estimate for the remainder in the Schmidt
expansion. First it will give a lower bound on the leading
coefficient. A further choice of weights will then complete
the global argument.

In a splitting $\R^3=\omega^\perp\times\R\omega$ write the Schmidt
expansion $f=\sum_i\sqrt{\lambda_i}\,g_i\otimes v_i$ in decreasing
order, with orthonormal systems and $\sum_i\lambda_i=1$.
Choose $\omega$ maximizing $P(\omega)=\sum_i\lambda_i^2$. This is
continuous since it is the pairing of $f\otimes f$ with its image
under exchange of the two line coordinates. Indeed the pairing
gives $\sum_i\lambda_i^2$ by orthonormality, and the exchange is a
continuous family of orthogonal changes of variables, acting
strongly continuously on $L^2$. Put $g=g_1$, $v=v_1$, $h=g\otimes v$ and write
\[
 M(\omega)=2\pi\int\Big(\sum_i\lambda_i|g_i|^2\Big)^2,\qquad
 f=\frac{h+tr}{\sqrt w},\qquad w=1+t^2=\frac1{\lambda_1},\quad t\ge0.
\]
Write $D=D(g)$ and keep $u,V,\delta$ for $v$. Integrating the
densities
\[
 P_4=2\pi\int_{\R^2}|g|^4,\qquad P_6=\pi\sqrt3\int_\R |v|^6,
 \qquad P_{10}=(\|v_\theta\|_p/\|G_1\|_p)^{10}
\]
over time gives $1-D,1-V,1-\delta$ respectively. Writing
$A_\theta=\|g_\theta\|_p/\|G_2\|_p$ and
$B_\theta=\|v_\theta\|_p/\|G_1\|_p$, we have
$F(h)=\E_\theta(A_\theta^5)^{2/3}(B_\theta^{10})^{1/3}$.
H\"older in time and \eqref{eq:inter} yield
\begin{equation}\label{eq:holder}
 F(h)\le[k(1-D)]^{2/3}(1-\delta)^{1/3}
 \le (2k(1-D)+1-\delta)/3 .
\end{equation}
For each unit planar Gaussian $\gamma$,
$\ip f{\gamma\otimes v}=\sqrt{\lambda_1}\ip g\gamma$.
Thus Proposition~\ref{gaussian} gives
$m_2(g)<.639w$. For $t=0$, Proposition~\ref{planar} forces
$D\ge.145$, so $K=F(h)<1$ by \eqref{eq:mixed} and \eqref{eq:holder}.
Hence $t>0$, $r$ is unit and $r\in g^\perp\otimes v^\perp$.

Put $X=2\pi|g|^2$, $Y=\pi\sqrt3|v|^4$,
$x_\theta=\int_{\R^3}X|r|^2$, $x=\E_\theta x_\theta$, and
\[
 Z=|h|^{4/3}/J=\alpha_* X^{2/3}Y^{1/3},
 \qquad \alpha_*=(625\sqrt5/972)^{1/3}<\alpha=1.12867 .
\]
In particular $\int X\bar h r=\int Y\bar h r=0$ by the two
orthogonality conditions, and $\int Y|r|^2\le 1/3$ by expanding $r$
in orthonormal planar coefficients and applying \eqref{eq:cross}.
To use the same orthogonality in the linear term against $Z$, we
subtract a spatial mean in each factor.

\begin{lemma}\label{centering}
For any row below, with $c_4=.805c'_4$, at almost every angle
\begin{equation}\label{eq:cent}
 \left|\int_{\R^3} Z\overline h r\right|+c_0\int_{\R^3} Z|h|^2
 \le\alpha(c_1P_4+c_2x_\theta)^{2/3}(c_3P_6+c_4P_{10})^{1/3}.
\end{equation}
\[
\begin{array}{ccccc}
 c_0&c_1&c_2&c_3&c'_4\\ \hline
 1.70&1.6985&.0258&.7047&.9987\\
 1.75&1.7421&.0222&.7020&1.0641\\
 1.55&1.5551&.0250&.7850&.7554
\end{array}
\]
\end{lemma}
\begin{proof}
Use expectation $E$ for spatial probability $|h|^2$. Write
$U=X/P_4$, $V'=Y/P_6$, $W=r/h$ (zero at zeros),
$b^2=EU^{2/3}$, $y^2=E(V')^{1/3}$ and $z^3=x_\theta/P_4$.
Then $EU=EV'=1$, $b,y\le1$ and $E|W|^2\le1$.
The conditional mean of $W$ in either variable vanishes. For
example, integration in the line variable against $|v|^2$ gives
$g^{-1}\int\overline v r=0$ wherever $g\ne0$. Orthogonality
persists at every time since the evolution acts separately on the
two factors. Thus
\[
 |E\,U^{2/3}(V')^{1/3}W|
 =|E(U^{2/3}-b^2)((V')^{1/3}-y^2)W|
 \le\sqrt{2(1-b^3)(y-y^4)}\,\frac{z+b}{\sqrt{2z+b}} .
\]
Indeed put $s=U^{1/3}$ and factor $s^2-b^2$ as
$(s-b)\sqrt{2s+b}$ times $(s+b)/\sqrt{2s+b}$.
The first factor has mean square $2(1-b^3)$ and is independent of
$(V')^{1/3}-y^2$, whose mean square is at most $y-y^4$.
For the remaining factor use Cauchy--Schwarz and
$E[(s+b)^2|W|^2/(2s+b)]\le(z+b)^2/(2z+b)$.
This follows by Jensen, since $b+s^2/(2s+b)$ is increasing and
concave in $s^3$, $EU|W|^2\le z^3$, and missing mass can be placed
at zero.

Add $c_0b^2y^2$ to the displayed upper bound. The result is at most
$(c_1+c_2z^3)^{2/3}(c_3+c'_4y^6)^{1/3}$ for the three rows.
To check this scalar inequality let
\[
 C=(c_1+c_2z^3)^2(c_3+c'_4y^6),\quad R=c_0b^2y^2,\quad
 P=2(1-b^3)(y-y^4)(z+b)^2,\quad Q=2z+b .
\]
Cubing and isolating the square root reduces it to
$L=Q(C-R^3)-3RP\ge0$ and $QL^2-P(3QR^2+P)^2\ge0$.
Substitute $z=s/(1-s)$ and clear denominators. The Bernstein tests
on the unit cube described in Appendix~\ref{checks} use respectively
$(5,688),(6,1072),(5,556)$ boxes. Use continuity at $Q=0$.
Multiplying back and using
$P_6y^6=\sqrt3(3/5)^{3/2}P_{10}\le.805P_{10}$ proves the lemma.
\end{proof}

\smhead{A weighted product estimate}
We allow the coefficient in Young's inequality to take two values.
This gives a gain whenever the planar and line densities put
appreciable mass on opposite arcs.

For an arc $I$ of $\zeta=e^{2i\theta}$ write $M_4$ for the mass
of $P_4$ on $I$, and $M_6,M_{10}$ for those of $P_6,P_{10}$ on
its complement. The densities are well defined by parity.
Use $a,\beta$ as in \eqref{eq:signed}, $R=1-aw>0$,
$0\le j\le1$, $0<q_0\le q_1$ and $p_0>0$. Put
\[
 A=2tR(1-j),\quad U_0=j^2R^2,\qquad
 Q=(1-j^2)R^2-c_0A+\beta w^2 .
\]
For $Q\ge0$ we have
\begin{align}
 Kw^{1/3}T(1)
 &\le QF(h)+\frac{\alpha A}3\left[
 2q_1(c_1(1-D)+c_2x)+\frac{c_3(1-V)+c_4(1-\delta)}{q_0^2}\right]\notag\\
 &\quad+\frac\alpha3\left[2p_0(U_0(1-D)+t^2x)
 +\frac{U_0(1-V)+t^2/3}{p_0^2}\right]
 -A(GM_4+UM_6+WM_{10}),\label{eq:combined}\\
 G&=\tfrac{2\alpha}3 c_1(q_1-q_0),\qquad
 (U,W)=\tfrac\alpha3(q_0^{-2}-q_1^{-2})(c_3,c_4).\notag
\end{align}
Indeed the right side of \eqref{eq:signed} is
\[
 QF(h)+A\Big(c_0F(h)+\Re\int Z\overline h r\Big)
                +\int Z|jRh+tr|^2 .
\]
For the middle term apply \eqref{eq:cent} and
$3a_1^{2/3}a_2^{1/3}\le2qa_1+a_2/q^2$, with $q=q_0$ on $I$
and $q=q_1$ elsewhere. Use the larger coefficient throughout for
$x_\theta$. For the last term use the same inequality with $p_0$
on $X,Y$ and $\int Y|r|^2\le1/3$ from \eqref{eq:cross}.
This proves \eqref{eq:combined}. Equal weights remove every arc term.

\section{The leading Schmidt coefficient}\label{sec:schmidt}
The choice of splitting is used in this section. In addition to
the size of the leading coefficient we need an estimate for the
mixed integral $x$ which improves as the planar deficit decreases.
\begingroup
\begin{proposition}\label{schmidt}
For the chosen splitting, provided $t>0$, we have
\[
 \lambda_1>.76,\qquad t<.562,\qquad
 x\le\min\left\{\tfrac12,\frac{D+1.5t^4}{2t^2w},\frac{7D}{9t^2}\right\}.
\]
\end{proposition}

\begin{proof}
\emph{The perpendicular circle.}
Swapping the two line coordinates in direction $\nu\perp\omega$
fixes the center of the planar pair and reflects its relative coordinate
across the line normal to $\nu$ in the plane. Averaging these reflections
gives the circle average in the relative coordinate, precisely the planar
two-copy projection. Pair with $f\otimes f$ and expand in Schmidt
form. Orthogonality in the untouched line coordinates and
\eqref{eq:cross} give
\[
 \av_{\nu\perp\omega} P(\nu)=
 \sum_{i,j}\lambda_i\lambda_j X(g_i,g_j)=M(\omega),\qquad
 X(p,q)=2\pi\int |p|^2|q|^2 .
\]
This is \eqref{keyintro} in the oscillator coordinates.
Thus $M\le P$ by choice of $\omega$. Also $X(g,g_i)\le1/2$
for $i>1$ by symmetry of the projection, so $x\le1/2$.

\emph{Two tests of the Schmidt coefficients.}
Write $\ell=\lambda_1$, $B=\sum_i\lambda_i|v_i|^2$ and
$a_i=\sum_j\lambda_j X(g_j,g_i)>0$ on the positive Schmidt indices.
The first choice of weights below tests one Schmidt term.
The second compares that term with all the others at once.
For nonnegative summable weights $s_i$ put
$S=\sum_i\lambda_i s_i/a_i$, $W=\sum_i s_i|v_i|^2$. Then
\begin{equation}\label{sc-test}
 4\pi^3\sqrt3\,J^3 K^3 S^2\le\pi\sqrt3\int B W^2.
\end{equation}
Indeed for finite support test the Euler equation with
$\sum_i\sqrt{\lambda_i}(s_i/a_i) g_i\otimes v_i$, bounded in
modulus by $\sqrt{GW}$ with $G=\sum_i\lambda_i s_i|g_i|^2/a_i^2$.
Twice applying Cauchy--Schwarz gives
\[
 JK S\le\left(\int |f|^2G\right)^{1/2}
         \left(\int |f|^{8/3} W\right)^{1/2}
 \le (S/(2\pi))^{1/2}(JK)^{1/4}\left(\int BW^2\right)^{1/4}.
\]
Take fourth powers and use monotone convergence.

The squared norm after symmetrizing a line triple is $1,1/3,1/6$
according as there are one, two or three distinct indices.
Thus \eqref{eq:cross} bounds $\pi\sqrt3\int B|v_i|^2|v_j|^2$ by
$(1+2\lambda_i)/3$ for $i=j$ and $(1+\lambda_i+\lambda_j)/6$
otherwise. Since $4\pi^3\sqrt3 J^3>.6955$ and $K\ge1$,
taking $s=e_i$ in \eqref{sc-test} yields
$a_i>\lambda_i\sqrt{3\cdot.6955/(1+2\ell)}$.
Summing against $\lambda_i$ and using $M\le P$ gives $\ell>.543$.

Put
\[
 m_i=\lambda_i/\ell,\qquad y^2=\sum_{i>1}m_i^2,\qquad
 b=a_1/\ell=1-D+t^2x,\qquad z=(1+y^2-b)/y^2 .
\]
Then $0<y\le t^2<1$ and
$\sum_{i>1}\lambda_i a_i=M-\ell a_1\le\ell^2 y^2z$.
Take $s_1=1$ and $s_i=m_i^2/y^2$ for $i>1$.
By Cauchy--Schwarz,
$\sum_{i>1}\lambda_i^3/a_i\ge
(\sum_{i>1}\lambda_i^2)^2/\sum_{i>1}\lambda_i a_i$,
so $S\ge1/b+1/z$. On the right of \eqref{sc-test}
use convexity to replace $W^2$ by the weighted average of
$(|v_1|^2+|v_i|^2)^2$ with the tail weights. The three bounds
for line triples, counting the mixed term twice, add up to $1+\ell+\lambda_i$. Hence
\begin{equation}\label{sc-pair}
 .6955(1/b+1/z)^2<\min\{2,1+\ell(1+y)\}.
\end{equation}

This single inequality gives $z>1.4$, and $z>1.55$ if $\ell\le.76$.
First, $1/b+1/z\ge (1+y)^2/(1+y^2)$ since $b+y^2z=1+y^2$,
so $y\ge1/2$ is impossible. For $y<1/2$ the left side of
\eqref{sc-pair} decreases in $z$ up to $1.55$ since $zy<b$ there.
At $z=1.4$ it is at least $.6955(1+1/1.4)^2>2$.
At $z=1.55$ use $1/b\ge 1+.55y^2$ to bound it below by
\[
 .6955\big((1+1/1.55)^2+1.1(1+1/1.55)y^2\big)
 >1+.76(1+y),
\]
where the difference has negative discriminant.

\emph{Using the planar remainder.}
Write $T_r=\sum_{i,j>1}m_i m_j X(g_i,g_j)$. Then
\[
 1+y^2\ge M/\ell^2=b+t^2x+T_r,\qquad
 (t^2x)^2\le(1-D)T_r\le T_r
\]
by Cauchy--Schwarz. Since $zy^2\ge t^2x+T_r$, we obtain
\[
 D=t^2x+(z-1)y^2\ge (2-1/z)t^2x+(1-1/z)t^4x^2 .
\]
This proves the bound $x\le 7D/(9t^2)$. If $\ell\le.76$, then
$.56\le t\le.92$ and $z>1.55$, so $x^2\ge 2x/3-1/9$ gives
\[
 1-D\le d(x):=1-\tfrac{42}{31}t^2x
                    -\tfrac{11}{31}t^4(2x/3-1/9).
\]

To rule out this interval, take the first row in Lemma~\ref{centering}
and use \eqref{eq:combined} with $q_0=q_1=p_0=1$,
\[
 a=.15,\quad\beta=.0405,\quad j=.54+t/2 .
\]
With $R,A,U_0,Q$ as there, $Q>0$ by the check below.
Use $F(h)\le K$, $1-V,1-\delta\le1$ and $1-D\le d(x)$.
Dividing by $K\ge1$ gives
\begin{multline*}
 w^{1/3}T(1)\le L(x):=Q+\frac{1.12867}{3}
 \Big[2(U_0d(x)+t^2x)+U_0+t^2/3\\
 +A\big(2(1.6985d(x)+.0258x)+.7047+.9987\cdot.805\big)\Big].
\end{multline*}
But $L$ is affine in $x$ and strictly below $w^{1/3}T(1)$ at
both endpoints $0,1/2$. This proves $\ell>.76$ and $t<.562$.

For precision, the five polynomials checked by the Bernstein test
of Appendix~\ref{checks} are
\[
 Q,\quad wT(1)^3-L(0)^3,\quad wT(1)^3-L(1/2)^3
 \qquad (.56\le t\le.92)
\]
and, to justify the tangent in \eqref{eq:signed},
\[
 H(s)=\frac{T(s^3)-T(1)-T'(1)(s^3-1)}{(s-1)^2},\qquad
 s^8 H(1/s) \qquad (0\le s\le1).
\]
Here $T'(1)>0$. Every coefficient on each of eight equal subdivisions
exceeds $10^{-4}$, as verified in \texttt{schmidt/check.py}.

\emph{The remaining bound on $x$.}
For orthogonal planar unit vectors $p,q$ we claim
$2X(p,q)\le X(q,q)+1/2$. For a line $\nu$ in the plane let
$\sigma_{q,\nu}$ be the reduced density matrix of $q$ on that line, obtained
by integrating $q(x,y)\overline{q(x',y)}$ in the perpendicular variable $y$.
The same averaged swap as above, paired with $p\otimes q$, gives
\[
 X(p,q)=\av_\nu\operatorname{Tr}(\sigma_{p,\nu}\sigma_{q,\nu}).
\]
Pair $\nu$ with its perpendicular $\eta$. Their mean contribution
is the expectation in $p$ of
$(\sigma_{q,\nu}\otimes I+I\otimes\sigma_{q,\eta})/2$.
Let $s\ge b'$ be the largest two squared Schmidt coefficients of
$q$ in this splitting, using $b'=0$ in rank one. Outside the span of
matched Schmidt products the operator has norm at most $(s+b')/2$.
Within the span the normalized component of $p$, if nonzero, is
orthogonal to $q$, hence has squared overlap at most $1-s$ with
the first product. Its expectation is at most $s(1-s)+b's$.
Both bounds are at most $(s^2+(b')^2+1/2)/2$, by completing squares.
Since $s^2+(b')^2\le\operatorname{Tr}(\sigma_{q,\nu}^2)$, averaging
proves the claim.

Keep just the diagonal of $T_r$ and use $m_i\le t^2$ for $i>1$.
The claim and $X(g,g_i)\le1/2$ give
\[
 T_r\ge y^2/2-2\sum_{i>1}m_i^2(1/2-X(g,g_i))
       \ge y^2/2-2t^4(1/2-x).
\]
Thus $D\ge2t^2x+T_r-y^2\ge 2t^2wx-1.5t^4$ since $y^2\le t^4$.
\end{proof}
\endgroup

\section{Separation of Gaussian widths}\label{sec:arcs}
Suppose $D<.145$. Put $y_2=1-m_2(g)$, $y_1=u$. By
Propositions~\ref{gaussian} and \ref{planar},
\begin{equation}\label{eq:near}
 1-.639w<y_2\le D/c,\qquad c=.439,\qquad t>.218,
\end{equation}
since $.439(1-.639(1+.218^2))>.145$.
Suppose also that $u\le.156$. To see why this is useful, let
$\gamma_2,\gamma_1$ be closest Gaussians to $g,v$. If they had
the same width, then $\gamma_2\otimes\gamma_1$ would be a Gaussian
in three dimensions. By the two orthogonality conditions on $r$,
\[
 m_3(f)\ge
 \frac{\big(\sqrt{.67\cdot.844}-.562\sqrt{.33\cdot.156}\big)^2}
      {1+.562^2}>.29,
\]
contrary to Proposition~\ref{gaussian}. Here we used
$m_2(g)>.67$, $m_1(v)\ge.844$ and $t<.562$. The argument below
uses the same observation quantitatively when the widths differ.
It gives a lower bound on the subtracted term in \eqref{eq:combined}.

To describe the arcs, first consider a centered Gaussian of real
width $a>0$. After the change of time variables, each of its
normalized critical time densities is
\[
 \frac{a}{\cos^2\theta+a^2\sin^2\theta}
 =\frac{1-r^2}{|e^{2i\theta}-r|^2},\qquad r=\frac{a-1}{a+1}.
\]
This follows by dilating the ground state by $\sqrt a$.
It explains the use of the disk coordinate and why we will
estimate the mass on opposite semicircles.

Independent translations and modulations center the two closest Gaussians without
changing the densities. In the width variable $(a-1)/(a+1)$, oscillator
evolution acts by rotations, and dilation $f(X)\mapsto
\ell^{d/2}f(\ell X)$ acts by $\psi_r(z)=(z+r)/(1+rz)$ with
$r=(\ell^2-1)/(\ell^2+1)$. The time measures are pushed forward by
the same maps on the circle. Indeed for dilation the old angle
$\theta'$ is sent to $\tan\theta=\ell^{-2}\tan\theta'$ by the lens
transform. In free coordinates each spatial norm power in the
densities scales by $\ell^2$, the Jacobian for time.

By common symmetries put the two widths at $s,-s$, $0\le s<1$.
First put one at zero, rotate the other to the negative real axis,
then apply $\psi_s$ where $2s/(1+s^2)$ is the distance from zero to
the latter point. Take $I=\{\Re\zeta\ge0\}$. In the plane apply
$\psi_{-s}$, and on the line first negate the disk variable then
apply $\psi_{-s}$. In these individual coordinates the closest
Gaussians are the ground states and the two assigned arcs both become
$|\arg\zeta|\le\pi/2+2\arctan s$.

For $0\le z<1$, take a common test width with local
coordinates $-x_2,-x_1$ given by
\[
 x_2=zs,\qquad x_1=\frac{s(2-z-zs^2)}{1+(1-2z)s^2}.
\]
Indeed, in the common disk the two coordinates give the same point
$\psi_s(-x_2)=-\psi_s(-x_1)$. Equivalently,
$\operatorname{arctanh}x_1=2\operatorname{arctanh}s-
\operatorname{arctanh}(zs)$, so both $x_d$ are nondecreasing in $s$. If $Y_d$ is the modulus of the
corresponding overlap in dimension $d$
then Schmidt orthogonality and Proposition~\ref{gaussian} give
\[
 Y_2Y_1-t\sqrt{(1-Y_2^2)(1-Y_1^2)}\le m,\qquad m=\sqrt{.191w}.
\]
Indeed the tensor of these test Gaussians is a unit
three-dimensional Gaussian in the common coordinates, and its
projection onto $g^\perp\otimes v^\perp$ has norm
$\sqrt{(1-Y_2^2)(1-Y_1^2)}$.
Write $Y_1=\cos a_1,Y_2=\cos a_2$ with both angles in $[0,\pi/2]$.
For $b=\cos((a_1+a_2)/2)$ and $c'=\cos((a_1-a_2)/2)$ this gives
$(1+t)b^2+(1-t)(c')^2\le 1+m$. Maximizing $2bc'$ with $0\le c'\le1$
yields
\begin{equation}\label{sum}
 Y_1+Y_2\le S(t)=
 \begin{cases}
 (1+m)/\sqrt{1-t^2} & 1+m\le2(1-t),\\
 2\sqrt{(m+t)/(1+t)} & 1+m>2(1-t).
 \end{cases}
\end{equation}
Indeed the quadratic in $(c')^2$ for the upper bound on $(2bc')^2$
has vertex $(1+m)/(2(1-t))$. Both formulas increase in $t$.

To use \eqref{sum} we estimate the arc integrals and the Gaussian
inner products together. Applying Cauchy--Schwarz separately to
the two estimates would lose the cancellation in $N_d$ below.
Take $\phi\le\pi/2+2\arctan s$ with $\phi>0$, $\mu=\phi/\pi$ and
positive tangent points $b_1,b_2$. Use
\[
 u_4=4G b_2^3,\quad u_6=6U b_1^5,\quad u_{10}=10W b_1^9,
 \qquad r_4=1/2,\quad r_6=2/3,\quad r_{10}=2/5 .
\]
Let $\mathcal I_2=\{4\}$ and $\mathcal I_1=\{6,10\}$. For a common $\lambda\ge0$ put
\begin{align*}
 Z_d&=(1-x_d^2)^{d/4},\qquad
 B_d=\mu\sum_{j\in \mathcal I_d}u_j+\lambda Z_d,\qquad
 E_d=-\mu\sum_{j\in \mathcal I_d}\frac{j-1}j b_d u_j,\\
 N_d^2&=\sum_{n\ge2}\frac{(d/2)_n}{n!}
 \left(\frac{\sin(n\phi)}{n\pi}\sum_{j\in \mathcal I_d}u_j r_j^n+
                 \lambda Z_d(-x_d)^n\right)^2 .
\end{align*}
Here $(a)_n$ is the rising factorial. Then
\begin{equation}\label{arc}
 GM_4+UM_6+WM_{10}\ge
 \sum_{d=1,2}\big(E_d+B_d\sqrt{1-y_d}-N_d\sqrt{y_d}\big)-\lambda S(t).
\end{equation}
In fact, with the radial coefficients $h_n$ of the factor in its own coordinates, we have $h_0=\sqrt{1-y_d}$,
$h_1=0$ by variation of the width and $\sum_{n\ge2}|h_n|^2\le y_d$.
For clarity, take the orthonormal radial functions
$\Phi_n=G_d L_n^{d/2-1}(|X|^2)/\sqrt{c_n}$, $c_n=(d/2)_n/n!$.
The generating function
\[
 \sum_{n\ge0}\sqrt{c_n}\,\xi^n\Phi_n
 =G_d(1-\xi)^{-d/2}\exp(-|X|^2\xi/(1-\xi))
\]
has norm $(1-|\xi|^2)^{-d/4}$ and width $(1+\xi)/(1-\xi)$.
For a spatial exponent $p$, pairing it with $G_d^{p-1}/\int G_d^p$ gives
$(1-(1-2/p)\xi)^{-d/2}$.
For each $j\in \mathcal I_d$ spatial H\"older gives
\[
 P_j^{1/j}\ge\Re\sum_{n\ge0}
 h_n\sqrt{(d/2)_n/n!}\,r_j^n e^{-2in\theta}.
\]
The exponent in spatial H\"older is $4,6,10/3$ for $j=4,6,10$,
respectively. Apply the tangent inequality for the $j$th power
at $b_d$ and integrate on $|\arg\zeta|\le\phi$. Add the bound
\[
 Y_d\ge Z_d\Re\sum_{n\ge0}h_n\sqrt{(d/2)_n/n!}\,(-x_d)^n
\]
with coefficient
$\lambda$, then use Cauchy--Schwarz on the combined coefficients
for $n\ge2$. Summing and applying \eqref{sum} proves \eqref{arc}.

\section{A Gaussian line factor}\label{sec:replace}
We return to the leading factors $g,v$. When $v$ is close to a
Gaussian, replacing it by that Gaussian gives a stronger quadratic
bound on the remainder. The required multiplier estimate is
Lemma~\ref{weight}.

Suppose $D\ge.145$ and $u\le u_0\le.043$, $u_0>0$. Put $m=1-u$.
Use a common symmetry to put the closest Gaussian of $v$ at $G=G_1$.
These symmetries act separately on the factors and preserve $D$ and
$x$ by \eqref{eq:cross} and polarization. Write
\[
 v=\sqrt m\,G+v_*,\quad h=g\otimes G,\quad W=w/m,\quad
 \rho=(g\otimes v_*+tr)/\sqrt m,\quad q=1-aW.
\]
Then $\sqrt W f=h+\rho$, $\rho\perp h$ and $v_*$ is supported
in Hermite degrees at least three. Also
$F(h)\le(k(1-D))^{2/3}<.965$ by \eqref{eq:holder}.
We will estimate $\int Z|qh+\rho|^2$ for $Z=|h|^{4/3}/J$.
In this section $h$ denotes the new test function.
Here $X=2\pi|g|^2$ as before, and $A,B,E,F_0,H_0$ below are local
constants.

\smhead{A multiplier}
Set
\[
 \nu(z)=e^{-2z^2/3},\qquad \kappa=(5/3)^{3/2}2^{-2/3},\qquad
 Z=\kappa X^{2/3}\nu,
\]
and let
\[
 A=.74841,\quad B=.30930,\quad E=.57659,\quad
 F_0=.271,\quad H_0=.201 .
\]
\begin{lemma}\label{weight}
There are bounded real functions $M,C$ on $[0,1]$ with the following
property. Let $L$ multiply even functions by $M(\nu)$ and odd functions
by $4\kappa^3\nu^3/(27E^2)$. For $X\ge0$, $c\in\mathbb C$ and
$b\perp G$ in $L^2(\R)$,
\begin{equation}\label{mult}
 \kappa X^{2/3}\int_\R\nu |cG+b|^2
 \le (AX+B)|c|^2+EX\|b\|_2^2+\ip{Lb}b
       +2\Re\left(\bar c\int_\R C(\nu)G b\right).
\end{equation}
For the unit Hermite functions $\phi_j$ one has $\ip{L\phi_j}{\phi_j}\le F_0$ for $j\ge1$ and
$\ip{L\phi_j}{\phi_j}\le H_0$ for $j\ge3$.
\end{lemma}
\begin{proof}
The degree nine Bernstein coefficients
of $M-.002$ and $C$, respectively, multiplied by $10^5$, are
\begin{align*}
 &(50,416,27024,-71871,234987,-283594,293047,34904,73213,110996),\\
 &(0,-71128,87464,-150271,140829,-76719,73882,31664,63180,75050).
\end{align*}
Put $s=X^{1/3}$. The odd part follows by maximizing
$\kappa s^2\nu-Es^3$. For the even part we can subtract any constant
from $C$ by orthogonality. Completing the square reduces the claim to
\begin{align*}
 p&=M+EX-\kappa s^2\nu>0,\\
 \kappa s^2\sqrt{3/5}
 &+\min_{\lambda\in\R}\int_\R
 \frac{(C-\kappa s^2\nu-\lambda)^2}{p}\,G^2\,dz\le AX+B .
\end{align*}
For $s\ge6$ use $M\ge0$, $|C|\le2$ directly in \eqref{mult} and
$2\kappa s^2+2<\min(A,E)s^3$. For $s=i/100$, $0\le i\le600$, we
check the two displays with $X$ replaced in $p$ and $AX+B$ by
\[
 X_-=s^3-3(s+.01)/40000.
\]
This suffices by linear interpolation of the even part of \eqref{mult} in $s$. Indeed
the left side is convex and on each interval the chord of $s^3$ exceeds
$s^3$ by at most $6s_{\max}(.01)^2/8$.

Divide $[0,1]$ in $\nu$ into $128$ equal intervals. All local Bernstein
coefficients of $p$ are positive. If $p_j,d_j$ are the local coefficients
of $p,C-\kappa s^2\nu$, the quotient is bounded above by the Bernstein
polynomial with coefficients $(d_j-\lambda)^2/p_j$, by Cauchy--Schwarz.
Integrate these polynomials using
\[
 \int_{\nu\le a}\nu^jG^2\,dz
 =\frac{\operatorname{erfc}\left(\sqrt{-(3/2+j)\log a}\right)}
 {\sqrt{1+2j/3}},
\]
then minimize the resulting quadratic in $\lambda$. The script
\texttt{line/multiplier.py} checks strict negativity of the excess
at all nodes using 240-bit real balls.

For the diagonal estimates Mehler's formula gives
\begin{align*}
 H_n(a)&=\int_\R e^{-az^2}|\phi_n(z)|^2\,dz
 =\frac{\sum_{2j\le n}\binom n{2j}\binom{2j}j(a/2)^{2j}}{(1+a)^{n+1/2}}\\
 &=\frac1{\sqrt{1+a}}\av_\theta\left(\frac{1+a\cos\theta}{1+a}\right)^n .
\end{align*}
The script checks degrees one through $79$ directly. Both multipliers
are bounded above by $.00251+1.12\nu$, by Bernstein coefficients on
$64$ subintervals for the even one. For $n\ge80$ use
$H_n(2/3)\le H_{80}(2/3)$.
\end{proof}

\smhead{Cancellation of the two cross terms}
Write $r=r_0\otimes G+r_*$ with $r_*$ orthogonal to the line ground
state. Set
\[
 e=\|r_0\|_2^2,\qquad y=\int X|r_0|^2,\qquad
 I=\left|\int X\bar g r_0\right|.
\]
For any planar $p\perp g$,
\begin{equation}\label{polar}
 \left|\int X\bar g p\right|^2\le
 D\left(\tfrac12\|p\|_2^2-\int X|p|^2\right).
\end{equation}
Indeed let $P$ be the planar two-copy orthogonal projection in
\eqref{eq:cross}, which averages rotations of the relative coordinate.
The vectors $g\otimes g$ and $(g\otimes p+p\otimes g)/2$ are
orthogonal. Their projected squared norms are $1-D$ and $\int X|p|^2$
by the polarized projection identity, and the projected inner product
has modulus $|\int X\bar g p|$. Apply Cauchy--Schwarz to their
projections by $1-P$.

Assume first $u>0$. In the line space $v^\perp$ take the first
basis vector $(G-\sqrt m\,v)/\sqrt u$. The corresponding coefficient
of $r$ is $r_0/\sqrt u$. Apply \eqref{polar} and add the nonnegative
deficits of the other coefficients. We obtain
\[
 b_0=\frac{I^2}{Du}\le\frac12-x,\qquad
 b_0\le(e/2-y)/u\le e/(2u).
\]
Moreover $r\perp v$ in the line variable gives
\begin{equation}\label{cancel}
 \int_\R\overline{v_*}r_*=-\sqrt m\,r_0,\qquad
 \|r_{\ge3}\|_2^2\ge me/u ,
\end{equation}
where the subscript denotes line degrees at least three. These identities
and inequalities persist after evolution, with the norm interpreted
over all spatial variables in the second one.

In Lemma~\ref{weight} use
\[
 c=qg+tr_0/\sqrt m,\qquad b=(g\otimes v_*+tr_*)/\sqrt m .
\]
In the term involving $C$, first integrate in the plane. Unitarity
removes the planar evolution and each remaining time frequency is
nonzero since $b$ has no ground component. Hence the term vanishes
on averaging. The same calculation retains only the diagonal of $L$
in the Hermite basis. Since each planar coefficient of $r$ is orthogonal
to $g$, the integrated $L$ term is at most
\[
 \frac{H_0 u+F_0 t^2(1-e)}m-(F_0-H_0)t^2 e/u .
\]
These calculations follow first for finite expansions and then by
boundedness of $L,C$. The terms with $X$ are integrable by the
planar projection inequality.

The cross term from $AX|c|^2$ has coefficient $2Aqt/\sqrt m$
in front of $\Re\int X\bar g r_0$. By \eqref{cancel}, the term
$EX\|b\|^2$ contributes $-2Et/\sqrt m$ to the same coefficient.
Using $y\le e/2$ and $A>E$ gives
\begin{align}
 \int Z |qh+\rho|^2
 &\le q^2(A(1-D)+B)+\frac{E(t^2x+u(1-D))+F_0t^2+H_0 u}m \notag\\
 &\quad +\frac{2|Aq-E|t I}{\sqrt m}
    +\frac{t^2 e}m\left(\frac{A-E}2+B-F_0\right)
      -(F_0-H_0)t^2e/u . \label{eq:error}
\end{align}
For $u=0$, $r_0=0$. Set $b_0=0$ and replace the entire second line
by zero.

Apply \eqref{eq:signed}. Require $A(1-aw/(1-u_0))>E$ and put
\[
 H=F_0-H_0-\left(\frac{A-E}2+B-F_0\right)\frac{u_0}{1-u_0}>0,
 \qquad c_*=(A(1-aw)-E)t\sqrt{\frac{u_0}{1-u_0}}.
\]
The second line of \eqref{eq:error} is at most
\[
 2c_*\sqrt{Db_0}-2Ht^2 b_0
 \le c_*\lambda D+(c_*/\lambda-2Ht^2)b_0 .
\]
Choose $\lambda>0$, $0\le\eta\le1$ with
$c_*/\lambda-2Ht^2\le\eta Et^2/m$.
Substitution gives the second test
\begin{align}
 K W^{1/3}T(1)
 &\le q^2(A(1-D)+B)+.965\beta W^2+c_*\lambda D\notag\\
 &\quad+\frac{Et^2}m\left((1-\eta)x+\eta/2\right)
       +\frac{Eu(1-D)+F_0t^2+H_0u}m .\label{test2}
\end{align}
Subtract $.999999 W^{1/3}T(1)$ from the right side of \eqref{test2}.
For fixed $t,D,x$ the result is convex in $1/m$, since $u/m=1/m-1$
and the coefficient of $q^2$ is positive. Hence we need only
check $1/m=1$ and $1/m=1/(1-u_0)$. The constraint on $\eta$ is
affine in the same variable.

\section{Proof of the sharp bound}\label{sec:finish}

Each pair $(D,u)$ falls into one of the four cases below.
In each case, \eqref{eq:combined} or \eqref{test2} gives a
contradiction. In \eqref{eq:combined} we use \eqref{eq:holder}
to bound $F(h)$.
\[
\begin{array}{lll}
\toprule
\text{Planar deficit}&\text{Line condition}&\text{Bound used}\\
\midrule
D\ge.145&u<u_0&\text{Gaussian replacement }\eqref{test2}\\
D\ge.145&u\ge u_0&\text{Equal weights, } (V,\delta)\ge(2u_0/3,b(u_0))\\
D<.145&u\ge.156&\text{Equal weights, } (V,\delta)\ge(.104,.05)\\
D<.145&u\le.156&\text{Two arcs, } (V,\delta)\ge(2u/3,.46u)\\
\bottomrule
\end{array}
\]
The threshold $u_0\in[0,.043]$ depends only on the interval for $t$.
The bounds are componentwise and follow from \eqref{eq:lineV}
and \eqref{eq:mixed}, since $b$ is increasing and $b(.043)<.05$.

The parameter choices are verified by computer as described in
Appendix~\ref{checks-final}. In every case the upper bound is
strictly smaller than the other side of the test with $K$ replaced
by $.999999$. The verification includes the tangent condition in
Lemma~\ref{signedlemma}, the restrictions on all weights, and
coverage of the full parameter region. Each comparison is proved
on a whole interval or rectangle.

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
The four cases exhaust the possibilities for the chosen splitting.
In every case the tested upper bound is strictly smaller than the
quantity required by $K\ge1$. Hence $K>1$ is impossible by existence of a maximizer. The value
at $G_3$ and homogeneity complete the proof.
\end{proof}

\begingroup
\section{Gaussian overlap}\label{sec:ga}
We prove Proposition~\ref{gaussian} by two tests of the variational
equation. The first uses a closest Gaussian; the second variation
of its overlap with $f$ controls two low Hermite components.
The second test allows an arbitrary line factor, whose overlap
with every translate and modulation of $G_1$ is bounded by the
first test.

Both suprema in the proposition, if positive, are attained. Unit Gaussians tend weakly
to zero as their parameters escape compact sets modulo phase. Against
smooth compactly supported tests this follows by the $L^1$ or $L^\infty$
bound at extreme scales, decay for escaping centers, the second derivative
test for unbounded quadratic phase coefficient (uniformly in the linear
term), and integration by parts for the remaining oscillations.
For $T$ also use compactness of the Hilbert--Schmidt contraction against
$f$. Common Schr\"odinger symmetries put the maximizing Gaussian at
$G_d$ in either case.

We recall our normalization of the Bargmann representation. Let
$H_\nu$ be the product of the probabilists' Hermite polynomials.
The correspondence
\[
 G_d(x)\frac{H_\nu(\sqrt2 x)}{\sqrt{\nu!}}
     \longmapsto \frac{Z^\nu}{\sqrt{\nu!}}
\]
is an isometry onto the space of entire functions square integrable
with respect to $\pi^{-d}e^{-|Z|^2}\dd Z$ on $\C^d$. The two
families are orthonormal bases. The evolution multiplies a
homogeneous polynomial of degree $j$ by $e^{-ij\theta}$.
Real orthogonal changes of variables act by the same substitutions
on the polynomials, as is seen from the transform kernel
$G_d(x)\exp(\sqrt2 x\cdot Z-Z\cdot Z/2)$.

In these coordinates the Gaussians near the constant include
$\exp(w\cdot U)$ for $w$ in a neighborhood of zero, where
\[
 U=\left(Z_1,\ldots,Z_d,\frac{Z\cdot Z}{\sqrt{2d}}\right).
\]
Indeed Gaussian integration sends $\exp(-a|x|^2/2+b\cdot x)$,
up to a scalar, to the exponential with coefficients
$\sqrt2 b/(1+a)$ and $(1-a)/(2(1+a))$ on $Z$ and $Z\cdot Z$.

\subsection{Testing the closest Gaussian}
Suppose $m_3(f)\ge .191$. Since $f$ is not a Gaussian,
$m_3(f)<1$. Write
$f=(G_3+\sqrt s\,h)/\sqrt{1+s}$ with $h$ unit and orthogonal to $G_3$,
$0<s=1/m_3(f)-1\le809/191$. Let $p_{d,\ell}$ denote its squared mass in
Hermite degree $d$ and spherical harmonic order $\ell$. Expand
\[
 |\ip{1+\sqrt s\,h}{\exp(w\cdot U)}|^2\le\|\exp(w\cdot U)\|^2
\]
in Bargmann coordinates. The linear terms give $p_{1,1}=p_{2,0}=0$.
The quadratic terms, varying the phase of $w$, give
$\sqrt s\,|w^\top B w|\le |w|^2$ with $B_{ij}=\ip h{U_iU_j}$.
Indeed the norm squared on the right has quadratic term
$|w|^2$, and rotating $w$ makes the quadratic term on the
other side real and nonnegative. Polarization, using $w+v$
and $w-v$ for two unit vectors, gives $\|B\|\le1/\sqrt s$. The fourth
column uses orthogonal products spanning $(3,1)$ and $(4,0)$, of
squared norms $5/3$ for $U_iU_4$ with $i\le3$ and $10/3$ for $U_4^2$.
Hence
\begin{equation}\label{ga-column}
 p_{3,1}+2p_{4,0}\le 3/(5s).
\end{equation}

Write $P$ for the oscillator evolution of $h$ divided by $G_3$, and
$\int_\mu$ for integration with $G_3^p\dd x/J$ and normalized angle.
We will prove
\begin{equation}\label{ga-mom} A=\int_\mu |P|^2\le .4656,\qquad
 C=\left|\int_\mu P^2\overline P\right|\le1,\qquad
 1.125 A+.172 C\le .4459+.086\cdot 3/(5s).
\end{equation}
The separate bounds suffice for small $s$. For larger $s$ we
need the last inequality, which takes account of the fact that
the same coefficients occur in both moments. We first explain
how the three bounds are used. For either row below and every $z\in\C$,
\[
 \Re(1+z)|1+z|^{4/3}\le
 \eta |1+z|^p+c+\Re(Lz+\beta z^2+\delta z^3)+|z|^2(\alpha+b\Re z).
\]
\[
\begin{array}{c|ccccccc}
 &\eta&c&L&\beta&\delta&\alpha&b\\ \hline
 s\le .6 &.009&.991&6.91/3&.471&-.0055&1.125&.09\\
 s\ge .6 &.00703&1.04&2.4677&.549&-.01185&1.0806&.0802
\end{array}
\]
For verification, put $|1+z|=(v/(1-v))^3$ and
$\cos\arg(1+z)=2u-1$. Multiplying the difference by $(1-v)^{10}$
gives a polynomial of bidegree $(3,10)$ in $u,v$. Alternating bisection
gives nonnegative Bernstein coefficients on $22$ and $64$ rectangles,
respectively. At $z=\sqrt s\,P$, pure powers of $z$ have mean zero
by their strictly one-sided time frequencies. Applying \eqref{eq:euler}
against $G_3$ gives
\[
 (1-\eta(1+s))(1+s)^{2/3} K\le c+s(\alpha A+b\sqrt s\,C).
\]
This contradicts $K\ge1$. Indeed, on $[0,.6]$ the right side is at most
$c+s(\alpha\cdot .4656+.775 b)$, and on $[.6,809/191]$ it is at most
$c+(\alpha/1.125)(.4459 s+.086\cdot3/5)$ since
$b\sqrt{809/191}\le .172\alpha/1.125$ in the second row. With $K=1$
the left side is concave and strictly exceeds these affine bounds at
the endpoints except for equality at zero. All endpoint checks use cubing.

\smhead{Quadratic and cubic moments}
For $q=3/5$, the variable $\sqrt2 x$ under $\mu$ has law $\sqrt q\,X$
with $X$ standard Gaussian in $\R^3$. One can first use finite Hermite sums. Indeed
$\|P\|_{L^p(\mu)}^p=F(h)$ and the ordinary Strichartz bound
gives convergence in this norm, hence also for the quadratic
and cubic moments. Put $u=|X|^2/2$ with law $\nu$
of gamma shape $3/2$ and unit scale, and $Z_j=(3/2)_j$ its $j$th moment.
The polynomial part in block $(d,\ell)$ is a spherical harmonic
(normalized for probability measure) times
\[
 R_{d,\ell}(u)=\frac{u^{\ell/2}L_n^{\ell+1/2}(u)}{\sqrt{Z_{n+\ell}/n!}},
 \qquad n=(d-\ell)/2 ,
\]
by orthogonality to lower degrees. The rising factorial is $(b)_j=b(b+1)\cdots(b+j-1)$, with
$(b)_0=1$. Thus $A=\sum a_{d,\ell}(q)p_{d,\ell}$,
where time and angular integration diagonalize the form and
\[
 a_{d,\ell}(v)=\int R_{d,\ell}(vu)^2\dd\nu
 =\sum_{j=0}^n\binom nj\binom{n+\ell+1/2}j v^{d-2j}(1-v)^{2j}.
\]
Here the Laguerre scaling formula expands $L_n^\lambda(vu)$ in
$L_{n-j}^\lambda(u)$ with coefficients
$\binom{n+\lambda}j(1-v)^jv^{n-j}$, by the generating function.
At fixed degree the binomial product increases with $n$. For $v\ge1/2$
in $[0,1]$,
\[
 a_n(v):=a_{2n,0}(v)=\frac1{v\pi}\int_0^\pi
 (v+(1-v)\cos t)^{2n+1}\dd t,\qquad
 a_{2n+1,1}(v)\le\sqrt{a_n(v)a_{n+1}(v)}\le a_n(v).
\]
The integral follows by expansion. The odd summands are bounded by
geometric means of the adjacent even summands since
$\binom{x+1}j/\binom xj$ decreases with $x\ge j$. This proves the
first bound of \eqref{ga-mom} by checking $(2,2),(3,1),(4,0)$.

Write $\mathcal T h=P$ and let
$\mathcal M(r\otimes t)=\mathcal T^*((\mathcal T r)(\mathcal T t))$
on finite Hermite tensors. Time averaging enforces addition of degrees.
For unit output $e=G_3 P_e(\sqrt2\,\cdot)$ of degree $d$, put
\[
 \Psi(x)=(2q)^{-3/2}\pi^{-3/4}
 e^{-(1-q)|x|^2/(2q)}P_e(x),\qquad w_j=Z_j/j!,\qquad n=\lfloor d/2\rfloor .
\]
Rotating both inputs to normalized sum and difference coordinates gives,
with $\Pi_i$ the degree projections,
\[
 \|\mathcal M^*e\|^2=\sum_{j\le n}w_j\|\Pi_{d-2j}\Psi\|^2
 \le w_n\|\Psi\|^2\le (25/24)^{3/2}w_na_n(3/4).
\]
Indeed the rotation preserves total degree, and diagonal evaluation sets
the polynomial arguments to $\sqrt{2q}X,0$. The sum coefficients are
those of $\Psi$ by $x=\sqrt q X$ and the squared evaluation norms at
zero have generating function $(1-t^2)^{-3/2}$. Squaring $\Psi$ gives
the last bound by Gaussian scaling.

For later use we need a bound strictly below one, uniformly
as the degree tends to infinity. The last expression decreases
for $n\ge1$. To see this, let $I_k$ be the average
of $((3+\cos t)/4)^k$ and $\rho_k=I_{k+1}/I_k$. Integration by parts gives
\[
 (k+1)\rho_k=\tfrac34(2k+1)-k/(2\rho_{k-1}).
\]
Starting at $\rho_1=19/24$, induction gives
$\rho_k\le(2k+2)/(2k+3)$ for $k\ge1$ since substituting the previous
bound gives at most $(2k+1)/(2k+2)$. Thus
$\rho_{k+1}\rho_k\le(k+1)/(k+2)$ by the same recurrence. Taking
$k=2n+1$ proves the claim. At $n=2,14$ the squared norm bound is below
$1,47/50$, respectively. Since $h$ starts in degree two, orthogonality
over output degrees now yields $C\le1$.

\smhead{Finite estimate for the last inequality in \eqref{ga-mom}}
For blocks $i,j,k$ with $d_i+d_j=d_k$ and angular orders $a,b,c$, put
\[
 B_{ijk}=\left(\int R_i(qu)R_j(qu)R_k(qu)\dd\nu\right)^2
 \frac{(2a+1)(2b+1)(2c+1)}{2\max(a,b,c)+1}
 \frac12\int_{-1}^1 P_a P_b P_c ,
\]
using Legendre polynomials normalized at $1$. This bounds the squared
trilinear form on individual unit vectors. Indeed the angular product map
on the Hilbert tensor product times its adjoint has kernel
$(2a+1)(2b+1)P_a(x\cdot y)P_b(x\cdot y)$ by the addition theorem.
The eigenvalue at order $c$ follows by Legendre orthogonality, and for
individual vectors we can place the largest order last by conjugation.
For the full tensor product of degrees $r,d-r$ the squared operator norm is
\[
 G_{d,r}=\max_c\sum_{a,b}
 B_{(r,a),(d-r,b),(d,c)}\,\frac{2\max(a,b,c)+1}{2c+1},
\]
since products with adjoints add over the orthogonal input blocks.

Keep individual masses through degree $15$, one per degree up to $45$
thereafter, and one for all degrees at least $46$. Write
$z_d=\sum_{\min(d_i,46)=d}p_i$ for $2\le d\le46$. Then $C$ is bounded by
\begin{align*}
 &\sum_{d_i+d_j=d_k<16,\ i\le j}(2-\mathbf1_{i=j})\sqrt{B_{ijk}p_i p_j p_k}
 +\sum_{16\le d<28}\sum_{2\le r\le d/2}
 (2-\mathbf1_{2r=d})\sqrt{G_{d,r}z_r z_{d-r}z_d}\\
 &\hspace{2em}+\sum_{d=28}^{46}\sqrt{\tfrac{47}{50}z_d
 \sum_{\min(r+t,46)=d}z_rz_t}.
\end{align*}
The last sum uses the uniform bound and Cauchy--Schwarz over the grouped
outputs, with ordered input pairs. For example, for a single output
degree $d\ge28$ the input tensor at this degree has squared norm
$\sum_{r+t=d}(\sum_{d_i=r}p_i)(\sum_{d_j=t}p_j)$ before grouping. For the last group, sum
these squared norms over the actual degrees $d\ge46$ before
applying Cauchy--Schwarz.

Here are the details of the rational check in \texttt{gaussian/overlap.py}.
For $A$ use the exact coefficients through $15$, then the largest per
degree, using $a_{23}(q)$ for the final group. For each term $K'\sqrt{xyz}$
in the first two sums use $u xy+v z\ge2\sqrt{uv}\sqrt{xyz}$ over three
placements of $z$, checking $\sum 2\sqrt{uv}\ge .172 K'$ by integer square
roots rounded down. For the last sum use a single placement with $xy$
replaced by the entire pair sum. All weights in
\texttt{Gaussian\_Weights.json} are integers in units of $10^{-10}$.
To the resulting majorant of $1.125A+.172C$ subtract
$\mu_0(p_{3,1}+2p_{4,0})$, $0\le\mu_0\le .086$, and add the stored
sum of squares $\|Vp\|^2$ in the mass vector. Writing the result as
$L\cdot p+p^\top H p$, the check gives
$(H_{ij}+H_{ji}+L_i+L_j)/2\le .4459$ for every pair. Averaging with
weights $p_i p_j$ and using \eqref{ga-column} proves \eqref{ga-mom}.

\subsection{Testing the best planar Gaussian factor}
We now know that $m_3(f)<.191$. Suppose $T\ge .639$. Take a maximizing $G_2\otimes w$ with $w$ the
normalized contraction, and write
\[
 h=G_2\otimes w,\qquad f=(h+tr)/\sqrt W,\qquad
 W=1/T,\qquad t=\sqrt{W-1}.
\]
The unit remainder $r$ has zero planar ground component and its line
coefficients at the two linear planar modes and the radial quadratic
mode are orthogonal to $w$, by varying the planar Gaussian with $w$
fixed. Set $r=0$ if $t=0$.

\smhead{Concentration on the line}
Let $D_j$ be the squared mass of $w\otimes w$ in Hermite degree $2j$
of the normalized difference coordinate. Then $\sum_jD_j=1$ by symmetry.
For the Bargmann image $A$ of $w$, $U(z)=e^{-|z|^2}|A(z)|^2$ is its
squared overlap with a translated, modulated $G_1$. Thus
\[
 U\le b:=191/639,\qquad \int U\dd\lambda=1,\qquad
 D_0=2\int U^2\dd\lambda,\qquad \dd\lambda=\dd z/\pi
\]
on $\C$, by $m_3(f)/T\le b$ and setting the difference variable to
zero in Bargmann coordinates, leaving $A(z/\sqrt2)^2$.

We show $D_0<.468$. Write $\mu(s)=\lambda\{U>bs\}$ and
$s=v e^{1-v}$, $0<v<1$. At $U(z_0)=bs$, the function
$A_0(z)=b^{-1/2}e^{-|z_0|^2/2-\overline z_0 z}A(z_0+z)$ satisfies
$|A_0(z)|^2\le e^{|z|^2}$. By phase and rotation arrange
$A_0(0)=\sqrt s$, $A_0'(0)\ge0$. For $\tau=\sqrt v$,
$H(\zeta)=e^{\tau\zeta-(1+v)/2}A_0(\zeta-\tau)$ has modulus at most
one on the unit circle and fixes $\tau$. Schwarz--Pick gives
$v+e^{(v-1)/2}A_0'(0)\le1$, hence $|\nabla\log U(z_0)|^2\le4(1-v)^2/v$.
On regular levels of positive height, coarea and $\Delta\log U=-4$ give
\[
 \int_{U=bs}|\nabla\log U|\dd\sigma=4\pi\mu(s),\qquad
 \int_{U=bs}|\nabla\log U|^{-1}\dd\sigma=-\pi s\mu'(s).
\]
Levels are compact by polynomial approximation and the Bargmann
evaluation bound. Coarea gives local absolute continuity since the
critical set of this nonconstant analytic density has area zero.
Isoperimetry with Cauchy--Schwarz, then the gradient bound, yield
$-s\mu'\ge\max(1,v\mu/(1-v)^2)$ wherever $\mu>0$ almost everywhere.
In particular $\mu/(1-v)$ is nonincreasing.

Take $u=.18784$, $s_0=u e^{1-u}$ and define
\[
 \mu_*(s)=
 \begin{cases}(1-u)^2/u+\log(s_0/s),&s\le s_0,\\
 (1-u)(1-v)/u,&s>s_0.\end{cases}
\]
Below $s_0$ the difference $\mu-\mu_*$ decreases while $\mu>0$,
and above $s_0$ the difference divided by $1-v$ decreases.
It therefore changes sign at most once, from positive to negative.
Since $\int_0^1\mu_*=(e^{1-u}-2(1-u))/u>1/b=\int_0^1\mu$, we get
\[
 D_0=4b^2\int_0^1s\mu\dd s\le4b^2\int_0^1s\mu_*\dd s
 =2b^2\left[\frac{s_0^2}2+
 \frac{1-u}u\left(e^{2-2u}\frac{2u^2+2u+1}4-\frac54\right)\right]<.468 .
\]
The exponential comparisons use Taylor sums through degree $24$ with
remainder at most the next term divided by $1-x/26$ at argument $x$.

\smhead{A weighted quadratic estimate}
Inside integrals use oscillator evolutions with normalized angle.
Set $b_j=4^{-j}\binom{2j}j$. Restrict $w\otimes w$ to the diagonal,
where the sum coordinate is $\sqrt2 z$ and the difference mode $2j$
takes value $(-1)^j\pi^{-1/4}\sqrt{b_j}$ at zero. Spatial then time
integration gives $\sqrt{2\pi}\int |w|^4=\sum_j b_jD_j\le(1+D_0)/2$.
For general $w$ this follows by first taking finite Hermite
expansions. The formula gives a bounded map into $L^4$, and the
limit agrees with the evolution by $L^2$ convergence.
Interpolating with the second moment gives
\[
 F(h)\le \sqrt{5/3}\,2^{-1/3}((1+D_0)/2)^{2/3}<.834 .
\]
For $\psi=ch+tr$, $c\in\R$, use
\[
 a=.535,\quad m=.71057,\quad s=.32138,\quad R=.511,\quad Q=.7753.
\]
We claim
\begin{equation}\label{ga-weight}
 J^{-1}\int |h|^{4/3}|\psi|^2
 \le ((m+s)D_0+Q(1-D_0))c^2+R t^2.
\end{equation}
Indeed for planar coordinate $X$, put
\[
 M=(1+a)\sqrt{2\pi}\int e^{-a|X|^2}|w|^2|\psi|^2,\qquad
 B=(3-2a)\int e^{-2(1-a)|X|^2}|\psi|^2 .
\]
H\"older bounds the left side by
$(5/3)^{3/2}[2(1+a)^2(3-2a)]^{-1/3} M^{2/3} B^{1/3}\le mM+sB$
by weighted AM--GM.

In planar frequency $\pm\ell$ use degree $2i+\ell$ modes
$\sqrt{i!/(i+\ell)!}\,G_2(X)|X|^\ell L_i^\ell(|X|^2)e^{\pm i\ell\arg X}$,
one copy at $\ell=0$. Write $V_{ij}(z)$ for the matrix of multiplication by
$(1-z)^{-1}\exp(-z|X|^2/(1-z))$ in this frequency and
$C_i=\binom{i+\ell}{\ell}$. By the Laguerre generating function and
radial integration,
\[
 \sum_{i,j}\sqrt{C_iC_j}\,V_{ij}(z)u^i v^j
 =\frac{(1-z)^\ell}{((1-zu)(1-zv)-(1-z)^2uv)^{\ell+1}} .
\]
Put $q=a/(1+a)$, $y=2(1-a)/(3-2a)$. Expand $\psi(X,z_1)w(z_2)$ in
planar modes and the sum and difference Hermite modes. In $M$ restrict
to the diagonal again. Spatial integration fixes sum degree and planar
frequency, then time integration fixes the total $N=2n+\ell$ of planar
and difference degrees. Odd difference modes vanish. For $0\le i\le n$
the difference degree is $2(n-i)$ and, absorbing the signs $(-1)^{n-i}$,
the matrix of $M$ on the block is
\[
 U_{ij}=\sqrt{b_{n-i} b_{n-j}}\,V_{ij}(q).
\]
Its norm is at most $1+a$, so the formula extends by continuity from
finite expansions, identifying the product by subsequences. For $B$
integrate first in the line and then in time to get the diagonal
$V_{ii}(y)$, unchanged on adjoining the unit factor $w$.

The blocks $N=0$ contribute $(m+s)c^2D_0$. For $N>0$, $d=2i+\ell$,
it suffices to prove
\[
 mU\le\operatorname{diag}(A_i),\qquad
 A_i=e_i(\delta_i-sV_{ii}(y)),
\]
where
\[
 \delta_i=\begin{cases} Q&d=0,\\R&d>0,\end{cases}\qquad
 e_i=\begin{cases}2& d=1\text{ or }(d,\ell)=(2,0),\\1&\text{otherwise}.\end{cases}
\]
Indeed the remaining ground mass is $c^2(1-D_0)$. For any planar
coefficient $v$ the squared even difference norm of $v\otimes w$ is
$(\|v\|^2+|\ip v w|^2)/2$ by symmetrization. This gives the factor two
on tangent modes after summation. Other odd allowances may be discarded
since $\delta_i-sV_{ii}(y)>0$ as seen below.

For $1\le N<30$, scale row and column $i$ of
$\operatorname{diag}(A_i)-mU$ by $\sqrt{C_i/b_{n-i}}$ to obtain a rational
matrix $P$. All coefficients of $\det(xI+P)$ are positive, proving
positivity by symmetry. For larger $N$ write $H_j(z)=V_{jj}(z)$ in
frequency zero. In any frequency $V_{ii}(z)$ is the constant coefficient of
$((1-z)+ze^{i\theta})^i((1-z)+ze^{-i\theta})^{i+\ell}$ by expansion.
Thus $V_{ii}(z)\le H_{\lfloor d/2\rfloor}(z)$ by absolute values, and
$H_j$ decreases. At $d=1$ use $1-y$ directly. As $H_1(y)\le1-y$ and
$Q-s\ge R-s(1-y)$ we have $A_i\ge R-s(1-y)>0$.
With $V$ the block compression at $q$, it suffices by interchanging
factors in the squared operator norm to bound
$m\|V^{1/2}\operatorname{diag}(b_{n-i}/A_i)V^{1/2}\|$ by one. For
$k=n-i\ge11$ the ratio is below $1/2$ by the preceding lower bound.
For $k\le10$, $d=N-2k\ge30-2k$. Bounding the excess over $1/2$ by
individual rank-one norms gives the upper bound
\[
 m(1+a)/2+
 m\sum_{k=0}^{10}\left(\frac{b_k}{R-sH_{15-k}(y)}-\frac12\right)_+
 H_{15-k}(q)<.9.
\]
This proves \eqref{ga-weight}.

Finally use \eqref{eq:signed} with $A=.09$, $\beta=.01321$ and
\eqref{ga-weight} with $c=1-AW$. We obtain
\[
 W^{1/3}((1-A)^2+\beta)\le
 ((m+s)\cdot .468+Q\cdot .532)(1-AW)^2+R(W-1)+.834\beta W^2.
\]
At both endpoints of $[1,1000/639]$ cubing gives the strict reverse
inequality, which persists by concavity of the difference.
The file \texttt{gaussian/projection.py} verifies the rational comparisons
in this subsection. This completes the proof of Proposition~\ref{gaussian}.
\endgroup

\begingroup
\section{Planar stability}\label{sec:plane}
\newcommand{\plI}{\mathcal I}
We prove Proposition~\ref{planar}, writing $m=m_2(g)$ and
$d=29/200$. A projection estimate for $g^{\otimes6}$ first gives
$m>.1956$ when $D<d$. Two weighted estimates for
$g\otimes g$ then force $m>.67$ and give the stated deficit
bound. The intermediate range is excluded by a variation which
decreases the nonnegative deficit by a fixed amount at each step.

\subsection{Reaching the two-copy range}
Let $P_k$ average over rotations of the relative coordinates at fixed
center, projecting onto functions of $\sum x_i$ and $\sum|x_i|^2$.
Write $C_k=\|P_kg^{\otimes k}\|^2$. Then $C_1=1$ and $C_2=1-D$.
The second identity follows from \eqref{eq:cross}. The point
of considering more copies is that $C_6/C_5$ can be estimated
in two quite different ways. Correlations on a sphere give a
lower bound in terms of $D$, while averaging over Gaussians
gives an upper bound in terms of $m$.
\smhead{A bound from below}
We adapt the conditional expectation argument for the Kac model
\cite{CCL,CGL}, giving the calculation for the parameters needed here.
For $2\le k\le5$ we claim
\begin{equation}\label{pl-rat}
 C_k^2\le C_{k-1}\{C_{k+1}+u_k(C_k-C_{k+1})\},
 \qquad u_k=(2k+1)/k^3 .
\end{equation}
On a relative sphere of $k+1$ particles, the centered, rescaled slots
are coordinates on the complex unit sphere in $\C^k$ along unit vectors
of mutual inner product $r=-1/k$ (project the standard basis off the
constant vector and normalize). Given one coordinate $z$, another has
the law
$r z+L(1-|z|^2)^{1/2}Z$, where $L^2=1-r^2$ and $Z$ is the first
coordinate on the unit sphere in $\C^{k-1}$. This conditional
expectation is self-adjoint, preserves polynomial degree and commutes
with rotations. Orthogonalizing $z^a\bar z^b$ against lower degrees
therefore gives an eigenfunction. Comparing leading terms gives
\[
 r^N\sum_{j=0}^{\min(a,b)}
 \binom aj\binom bj(1-k^2)^j\big/\binom{k-2+j}{j},
 \qquad N=a+b,
\]
since $\mathbb E|Z|^{2j}=1/\binom{k-2+j}j$. Polynomials are dense.

For $1\le N<240$ direct rational substitution gives the upper bound
$u_k$ (checked in the supplement). For $N\ge240$ assume $a\ge b>0$,
as $b=0$ is immediate. The eigenvalue is the expectation of
\[
 (r+iL\sqrt{b/a}\,Z)^a(r+iL\sqrt{a/b}\,\bar Z)^b .
\]
The weighted arithmetic mean of the squared moduli of the bases,
with weights $q=a/N$, $1-q$, is $r^2+L^2|Z|^2$. For $k\ge3$,
$|Z|^2$ has density $(k-2)(1-t)^{k-3}$, so the geometric mean bound
and integration give $(k-2)/(L^2(1+N/2))<u_k$.
For $k=2$ write $Z=e^{i\phi}$ and let $\delta$ equal $q$ times the
first squared modulus. The other weighted square is $1-\delta$, so
the product has modulus at most $e^{-N(\delta-q)^2}$ by
$q\log(q/\delta)+(1-q)\log((1-q)/(1-\delta))\ge2(q-\delta)^2$
(take two derivatives in $q$). Here
\[
 \delta-q=L^2(1-2q)-2rL\sqrt{q(1-q)}\sin\phi .
\]
For $q\ge.9$ this has modulus above $.3$. Otherwise the sine
coefficient has modulus above $.25$, so $|\delta-q|\le.1$
restricts $\sin\phi$ to an interval of length at most $.8$,
of probability at most $1/2$ by the arcsine density. Thus
$1/2+e^{-2.4}<u_2$ suffices.

Now form $k+1$ functions by placing $g$ in one slot and
$P_k g^{\otimes k}$ in the rest. On each relative sphere they are
the same function of their respective slots, with common mean
$P_{k+1}g^{\otimes(k+1)}$. Their pairwise inner product is therefore
at most $C_{k+1}+u_k(C_k-C_{k+1})$. After integration over the centers and radii, their inner
product is also the squared norm of the contraction of
$P_k g^{\otimes k}$ against $g$ in one slot.
Pairing that contraction with $P_{k-1}g^{\otimes(k-1)}$ gives $C_k$
by inclusion of projection ranges. Cauchy--Schwarz proves
\eqref{pl-rat}. Iterating gives, when $D<d$,
\begin{equation}\label{pl-ratio}
 \frac{C_6}{C_5}\ge 1-\frac{D}{\prod_{k=2}^5(1-u_k)}
 = 1-\frac{960D}{209}.
\end{equation}

\smhead{A bound from above}
Set $U=|\ip g\gamma|^2$ for
$\gamma=(a/\pi)^{1/2}\exp(-(a+ib)|x-y|^2/2+i\xi\cdot x)$, $a>0$,
and use
$d\nu=dy\,d\xi\,da\,db/((2\pi)^2 4\pi a^2)$.
Let $B$ be the squared projection of $g$ onto the orthonormal triple
$\sqrt{2a}(x_j-y_j)\gamma$ ($j=1,2$), $(1-a|x-y|^2)\gamma$.
We need only
\begin{equation}\label{pl-frame}
 \int U^k\,d\nu=\frac{C_k}{k^2(k-2)},\qquad
 k\int U^{k-1}B\,d\nu=3\int U^k\,d\nu \quad(k\ge3).
\end{equation}
For the first identity integrate the rank-one projections of
$\gamma^{\otimes k}$. In the orthogonal center coordinate
$X=k^{-1/2}\sum x_j$ the shifts are $(\sqrt k y,\sqrt k\xi)$.
Integration in $y,\xi$ gives $k^{-2}I$ by Plancherel. In the
relative coordinate $R$, radial isometry to $L^2(ds)$,
$s=|R|^2/2$, gives the vector
\[
 (2a)^{(k-1)/2}s^{(k-2)/2} e^{-(a+ib)s}/\sqrt{\Gamma(k-1)}.
\]
Plancherel in $b$ and the gamma integral in $a$ give $I/(k-2)$ on
radial functions.

For each member of the triple, replace one factor of
$\gamma^{\otimes k}$ by that member, sum over the slot and divide by
$\sqrt k$. The same frame integral results. For the linear members
only the unit center vector changes. For the radial member the
multiplier is
\[
 k^{-1/2}\big[(1-a|X-\sqrt k y|^2)+(k-1-2as)\big].
\]
The two parts are orthogonal after integrating the shifts, since the
center vectors are orthonormal. The second squared multiplier before
division by $k$ has mean $k-1$ in the gamma integral
($2as$ has shape $k-2$ and rate one). Thus the factor is
$(1+k-1)/k=1$. Testing against $g^{\otimes k}$ and summing proves
the other identity in \eqref{pl-frame}.

We use the elementary bound $B\le4(m-U)$. Move $\gamma$ to $G_2$
by unitary Gaussian symmetries. In Bargmann coordinates, where
$\zeta^i/\sqrt{i!}$ are the orthonormal Hermite monomials, consider
\[
 K=\exp(w\cdot\zeta+z\,\zeta\cdot\zeta/2),\qquad
 w=\lambda v,\quad z=\lambda\beta-\lambda^2 v\cdot v/2 .
\]
These are Gaussian multiples for $|z|<1$ by the Gaussian integral.
Choose $|v|^2+|\beta|^2=1$ to make the pairing $H(\lambda)$
of $K$ with the transform of $g$ (linear in $K$) satisfy
$|H'(0)|^2=B$, since the tangent basis is
$\zeta_1,\zeta_2,\zeta\cdot\zeta/2$ up to signs.
For $x=|\lambda|^2<1$, $s=|z|^2\le x$ by
$|z|\le\sqrt x|\beta|+x(1-|\beta|^2)/2$. Gaussian integration gives
\[
 \log\|K\|^2=-\log(1-s)+
 \frac{|w|^2+\Re(\bar z w\cdot w)}{1-s}
 \le -\log(1-s)+\frac{x-s}{1-s}\le-\log(1-x),
\]
since the numerator equals $x-s-x^2|v\cdot v|^2/4$.
Thus $|H|^2\le m/(1-x)$. Put $t=1-U/m$.
Schwarz--Pick at zero on the disk of squared radius $t/(1+t)$
gives $|H'(0)|^2\le m(1+t)(1-(1-t)/(1+t))^2(1+t)/t=4mt$.
At $t=0$ the derivative vanishes by maximality.
Using $k=6$ in \eqref{pl-frame} gives
$\tfrac98\int U^6\,d\nu\le m\int U^5\,d\nu$. Hence by
\eqref{pl-ratio}
\begin{equation}\label{pl-seed}
 D<d\quad\Longrightarrow\quad
 m>\frac98\frac{75}{144}\left(1-\frac{960d}{209}\right)
 =\frac{5235}{26752}>.1956 .
\end{equation}

\subsection{Two weighted estimates}
Normalize a closest Gaussian to $G=G_2$ and fix the phase so that
$g=\sqrt mG+h$, $h\perp G$. In the circular Bargmann coordinates
$(\zeta_1\pm i\zeta_2)/\sqrt2$, the linear and radial tangent vectors
are the two linear monomials and their product. Differentiating the
overlap in the real and imaginary directions shows that the only
coefficients $f_i$ besides $f_0=\sqrt m$ have
\[
 i\in\plI=\{(i_1,i_2)\in\mathbb N_0^2:\max(i_1,i_2)\ge2\}.
\]
Put $P=P_2$, $Q=I-P$, $A=g\otimes g$ and
$E=\sqrt m(G\otimes h+h\otimes G)$. We use the quantities
\[
 D=\|QA\|^2,\qquad B=\Re\ip{QA}{QE},\qquad
 e=\|QE\|^2,\qquad T=B-2mD.
\]
Since $Q(G\otimes G)=0$, for real $s$ with nonzero denominator we have
\begin{equation}\label{pl-var}
 D\left(\frac{g+s\sqrt mG}{\|g+s\sqrt mG\|}\right)
 =\frac{D+2sB+s^2e}{(1+2ms+ms^2)^2}
 =D+2sT+O(s^2).
\end{equation}

Only two weighted two-copy estimates will be needed. Their parameters
are as follows; the row numbers agree with the accompanying data.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Row & $[\rho_-,\rho_+]$ & $\lambda$ & $L$ & $c$\\
\midrule
0 & $[489/2011,407/1593]$ & $11/5$ & $104$ & $123/100$\\
10 & $[33/17,67/33]$ & $0$ & $48$ & $23/50$\\
\bottomrule
\end{tabular}
\end{center}
Each row supplies bounded positive weights $x_i$, constant and equal
to $c$ for $|i|\ge L$. In row 10, $x_i\ge11/50$ for every $i\in\plI$.
Put $p_i=2^{1-|i|}\binom{|i|}{i_2}$ and define
\[
 \vartheta(v)=\min_{\rho\in\{\rho_-,\rho_+\}}
 \{\rho v-d(1+\rho)(1+\rho+2\lambda\rho)\},\qquad
 z_i=\frac{x_i+(\lambda/2)^2(1-p_i)}{(1+\lambda/2)^2}.
\]
Writing $y_i=|f_i|^2$, set
\[
 W=\sum_i x_i y_i,\qquad Z=\sum_i z_i y_i,\qquad
 V=\sum_{i,j}\vartheta(x_i+x_j)y_i y_j.
\]
Here and below these indices range over $\plI$. The two-copy
estimates proved in the next subsection are
\begin{equation}\label{pl-rescale}
 2ms^2Z-V\le D+2(s-1)B+(s-1)^2e\qquad(s\in\R).
\end{equation}
This is an inequality for the tensor square after replacing the ground
coefficient by $s\sqrt m$. It requires only the indicated support of
the other coefficients. In particular, it does not require $G$ to
remain a closest Gaussian after this replacement.

The projection calculation below gives
$e=2m\sum_i(1-p_i)y_i$. Consequently
\[
 2m(1+\lambda/2)^2Z=2mW+(\lambda/2)^2e.
\]
The expression minimized in $\vartheta$ is concave in $\rho$.
For every $\rho\in[\rho_-,\rho_+]$, therefore,
\[
 V\le2\rho(1-m)W
 -d(1+\rho)(1+\rho+2\lambda\rho)(1-m)^2.
\]
Taking $s=1+\lambda/2$ in \eqref{pl-rescale} and cancelling gives
\begin{equation}\label{pl-form}
 D+\lambda B\ge2[m-\rho(1-m)]W
 +d(1+\rho)(1+\rho+2\lambda\rho)(1-m)^2.
\end{equation}
We will also use \eqref{pl-rescale} away from $s=1+\lambda/2$.
Define
\[
 F(t)=D+2(t-1)B+(t-1)^2e-d(1-m+mt^2)^2.
\]
Substitution of $s=t(1+\lambda/2)$ gives, whenever
$mt^2=\rho(1-m)$,
\begin{equation}\label{pl-endpoint}
 F(t)+\frac\lambda2tF'(t)\ge0.
\end{equation}

\begin{lemma}\label{pl-two-endpoints}
If $489/2500\le m<67/100$ and $D<d$, the two rows imply
$T\ge(d-D)/4$.
\end{lemma}
\begin{proof}
Put
\[
 a=\sqrt{\frac{489(1-m)}{2011m}},\qquad
 b=\sqrt{\frac{67(1-m)}{33m}}.
\]
Then $0\le a\le1<b\le3$ and $b\le16a/5$.
Equation~\eqref{pl-endpoint} gives
$F(a)+(11a/10)F'(a)\ge0$ and $F(b)\ge0$.
Write $h=1-a$, $k=b-1$, $\eta=11a/10$, $\delta=d-D$,
$s=2(B-2md)$ and $C=e-d(2m+4m^2)$. Expansion yields
\[
 \delta\le(\eta-h)s-h(2\eta-h)C,\qquad
 \delta\le ks+k^2C.
\]
The discarded terms are respectively
$dm^2h^2[h(4-h)-4\eta(3-h)]$ and $-dm^2k^3(4+k)$;
both are nonpositive because $h+k\le2\eta$ and $0\le h\le1$.
Multiply the first inequality by $k^2$ and the second by
$h(2\eta-h)$. The $C$ terms cancel. The remaining coefficients are
\[
 W_0=k^2+h(2\eta-h),\qquad
 V_0=k^2(\eta-h)+hk(2\eta-h).
\]
We have $W_0>0$ and $V_0>0$: indeed
$V_0/k=\eta(k+2h)-h(k+h)\ge k(k+h)/2$.
Also $V_0\le2W_0$, since $\eta\le2$ and $k\le2$.
Thus $\delta\le2s=4(B-2md)\le4T$.
\end{proof}

\smhead{Deduction of Proposition~\ref{planar}}
Row 10 first excludes $33/50\le m\le67/100$ when $D<d$:
take $\rho=m/(1-m)$ in \eqref{pl-form} to obtain $D\ge d$.
Suppose that $D_0<d$ for some unit vector with $m<33/50$.
Fix $\varepsilon=(d-D_0)/100$, so $0<\varepsilon\le1/500$.
At each step choose a closest Gaussian anew and set
\[
 g'=\frac{g-\varepsilon\sqrt mG}{\sqrt R},\qquad
 R=1-2\varepsilon m+\varepsilon^2m.
\]
As long as $D\le D_0$, the seed estimate \eqref{pl-seed} and
Lemma~\ref{pl-two-endpoints} give $T\ge3\varepsilon$.
Moreover $e\le4$, $R\le1$ and $R^2\ge1-4\varepsilon m$.
Equation~\eqref{pl-var} therefore gives
\[
 D'R^2=D-2\varepsilon B+\varepsilon^2e,
 \qquad D'+\varepsilon^2\le D.
\]
For the second inequality, add $\varepsilon^2R^2$ to the first
numerator and use $B\ge2mD+3\varepsilon$.
For any unit Gaussian the change in its inner product is at most
$\varepsilon$ before normalization. Hence the new maximum overlap
satisfies
\[
 m'R\le(813/1000+\varepsilon)^2,
 \qquad R\ge1-2\varepsilon,
\]
where $\sqrt{33/50}<813/1000$. These bounds imply $m'\le67/100$;
row 10 then forces $m'<33/50$. Iteration gives
$0\le D_j\le D_0-j\varepsilon^2$, a contradiction.
It follows that $m>67/100$ whenever $D<d$.

Finally use row 10 with $\rho=67/33$ and
$W\ge(11/50)(1-m)$. For $67/100<m<1$ this gives
\[
 \frac D{1-m}\ge
 \frac{11}{25}\left(m-\frac{67}{33}(1-m)\right)
 +\frac{29}{200}\left(\frac{100}{33}\right)^2(1-m)
 \ge\frac{29}{66}.
\]
The middle expression is affine in $m$, with endpoint values
$29/66$ and $11/25$. The case $m=1$ is immediate.

\subsection{Verification of the two-copy estimates}
We describe the exact finite assertions and the estimates which cover
all remaining degrees. The supplied weights are choices of rational
numbers; no assertion that they are optimal is used.

\smhead{The projection blocks}
Group the monomials of the two copies by total index $i+j=(a,b)$,
and write $n=a+b$. The center and difference change of variables
acts in each circular coordinate by
\[
 K_r(v;a)=[s^r](1-s)^v(1+s)^{a-v},\qquad
 R_a(v,r)=K_r(v;a)\sqrt{\frac{\binom av}{2^a\binom ar}}.
\]
Averaging relative rotations keeps equal powers of the two circular
difference coordinates. In the full block, consequently,
\[
 P=ZZ^*,\qquad Z_{ij,r}=R_a(i_1,r)R_b(i_2,r),
 \qquad 0\le r\le\min(a,b).
\]
Retain $i,j\in\plI\cup\{0\}$ and omit the ground block.
The block $(1,1)$ has no retained rows. In every other nonempty
block, call the two rows with a zero index the endpoints. For the
unit vector $e_0$ constant on them and zero elsewhere,
\[
 \ip{Pe_0}{e_0}=p_{ab}=2^{1-n}\binom nb.
\]
This follows from Vandermonde's identity and gives the formula
for $e=\|QE\|^2$ used above.

Give the endpoints diagonal weight $1-z_{ab}$ and the interior
weight $1+\vartheta(x_i+x_j)$; denote this diagonal matrix by
$\mathcal W$. The finite estimates prove
\begin{equation}\label{pl-block}
 \mathcal W-P-C\succeq0
\end{equation}
on retained symmetric vectors. Here the correction $C$ has a
nonnegative quadratic form after summing over the blocks of any
tensor square. Applying \eqref{pl-block} to
$(s\sqrt mG+h)\otimes(s\sqrt mG+h)$ proves
\eqref{pl-rescale}, since its image under $Q$ is $QA+(s-1)QE$.

\smhead{Correction by squares}
The table gives Gram factors indexed by differences $u=i-k$ and
labels $(i,k)$. For lexicographically positive $u$, divide the
integer row by $10^9\sqrt{i!k!}$, where $i!=i_1!i_2!$.
The labels satisfy $|i|+|k|\le U\le14$ for a specified cutoff $U$.
Reverse the pairs for negative $u$. For $u=0$ divide by $10^9$
only, and use the common last row for $(i,i)$ with $|i|>U/2$.
Missing rows are zero. If $H^u$ are the resulting Gram matrices, put
\[
 C^0_{ij,kl}=H^{i-k}_{(i,k),(l,j)},\qquad
 C_{ij,kl}=\sigma(C^0_{ij,kl}+C^0_{i'j',k'l'}),
\]
where primes interchange the circular coordinates and $\sigma>0$
is specified by the table. Since $i-k=l-j$, summing the forms of
$C^0$ on $v\otimes v$ gives Gram forms on
$(v_i\overline{v_k})_{i-k=u}$. The common tail label groups the
sum of $|v_i|^2$. This proves the required sign, including the
reflected part. It is the summed sign on tensor squares which is
used; individual block corrections need not be positive.

For $n\le14$, take one basis vector for each unordered pair
$\{i,j\}$, with value $\sqrt{i!j!}$ on each orientation.
The form $\mathcal W-P-C$ is rational in this basis. After
clearing positive denominators, exact elimination with positive
pivots and a zero final remainder proves that it is positive
semidefinite. There are $61$ nonempty blocks with $a\ge b$ per
row. The elimination traces are part of the supplied certificates.

For $n>14$ the correction is diagonal. Write
$h_i=C_{iT,iT}$ for any $|T|>7$, and $h_*=h_T$.
The corrected interior weights are
\[
 w_{ij}=1+\vartheta(x_i+x_j)-h_i-h_j+h_*.
\]
The endpoints still have weight $1-z_{ab}$. The two constants are
\[
 h_*^{(0)}=\frac{24451310506871596000}{10^{21}},\qquad
 h_*^{(10)}=\frac{14873609019591684000}{10^{21}}.
\]

\smhead{The scalar column test}
Write $p_0=p_{ab}$ and $z=z_{ab}$. If all interior $w_{ij}>1$,
it suffices to prove
\begin{equation}\label{pl-col}
 (1-p_0)^2\ge z\left(1-p_0+
 \sum_{\rm interior}\frac{|(Pe_0)_{ij}|^2}{w_{ij}-1}\right),
 \qquad
 |(Pe_0)_{ij}|^2=
 \frac{2\binom a{i_1}\binom b{i_2}K_b(|i|;n)^2}{4^n}.
\end{equation}
For the implication apply Cauchy--Schwarz to
\[
 (1-p_0)\ip v{e_0}
 =\ip{Qv}{Qe_0}
   +\sum_{\rm interior}v_{ij}\overline{(Pe_0)_{ij}},
\]
with $v$ symmetric and zero on omitted rows. The entry formula
follows by multiplying the two generating polynomials for $K$.
In particular the sum in \eqref{pl-col} is at most
$p_0(1-p_0)$ times the largest reciprocal.

For exact computation put $S=10^{21}$ and choose positive integer
lower weights $J_{ij}\le Sw_{ij}$ on retained rows. For $j>0$ put
\[
 \Delta_S(j)=\lfloor S^2/j\rfloor+1.
\]
When every interior $J_{ij}>S$, put $T_n=2^n$,
$g_n=T_n-2\binom nb$ and
\[
 Z_0=2\sum_{\rm interior}\binom a{i_1}\binom b{i_2}
       K_b(|i|;n)^2\Delta_S(J_{ij}-S).
\]
If $e_*$ is the common endpoint lower weight, the integer test
\begin{equation}\label{pl-integer-column}
 0<e_*\le S,\qquad
 (S-e_*)(g_nT_nS+Z_0)\le g_n^2S^2
\end{equation}
implies \eqref{pl-col}. Indeed $z\le1-e_*/S$, while each
reciprocal is at most $\Delta_S(J_{ij}-S)/S$.
When lower bounds $J_s>S$ depend only on $s=|i|$, let
$R_s=2K_b(s;n)^2\Delta_S(J_s-S)$. Vandermonde's identity gives
the sufficient larger sum
\begin{equation}\label{pl-degree-sum}
 Z_{\rm deg}=\sum_{s=2}^{n-2}\binom nsR_s-abR_2-abR_{n-2}.
\end{equation}
The subtractions remove the two omitted tangent modes $(1,1)$
and its reflected complement.

\smhead{A local difference operator}
The sufficient scalar column bound fails for some middle blocks.
Some blocks also have interior weights at most one. Another
scalar certificate follows from a local operator. On
\[
 X=\{0,\ldots,a\}\times\{0,\ldots,b\},\qquad
 \mu_{ij}=\binom ai\binom bj,
\]
let $\mathcal U$ be the span of $K_r(i;a)K_r(j;b)$,
$0\le r\le\min(a,b)$. Define
\begin{align*}
 (Lv)_{ij}={}&i v_{i-1,j}+(a-i)v_{i+1,j}
       -jv_{i,j-1}-(b-j)v_{i,j+1}-(a-b)v_{ij}.
\end{align*}
Terms outside $X$ have zero coefficient. The binomial identity
$\binom ai i=\binom a{i-1}(a-i+1)$ proves self-adjointness for
the measure $\mu$. The Krawtchouk recurrence
\[
 iK_r(i-1;a)+(a-i)K_r(i+1;a)=(a-2r)K_r(i;a)
\]
shows that $L\mathcal U=0$. Every $u\in\mathcal U$ is fixed by
the reflection $(i,j)\mapsto(a-i,b-j)$.

Set $F_x=\Delta_S(J_x)$ on retained rows, and zero elsewhere.
It suffices to show
\begin{equation}\label{pl-weighted-U}
 \sum_X\mu_xF_xu_x^2\le S\sum_X\mu_xu_x^2
 \qquad(u\in\mathcal U).
\end{equation}
Indeed $F_xw_x\ge S$ on retained rows, and conjugation to the
orthonormal columns of $Z$ gives
$\|\operatorname{diag}(w^{-1/2})Z\|\le1$. Duality proves
\eqref{pl-block}. Real and imaginary parts handle complex inputs.

Here is the certificate when only the endpoint orbit needs a
separate term. Let $\chi$ be its indicator, $F_0$ its common
value, $q=F_0-S/2$ and $d_x=S+q\chi_x-F_x$. The data give
$q\ge0$ and $d_x>0$. Choose an integer field $v$, an integer
$M>0$, and put
\[
 H=M\chi-Lv,\qquad B_*=10^{33},\qquad
 A_x=\left\lfloor\frac{B_*\mu_x}{d_x}\right\rfloor+1.
\]
It suffices to find $\beta>0$ with
\begin{equation}\label{pl-one-orbit}
 q\beta\le2B_*,\qquad \sum_X A_xH_x^2\le M^2\beta.
\end{equation}
In fact self-adjointness gives $\sum\mu_xH_xu_x=2Mu_{00}$.
Since $A_xd_x\ge B_*\mu_x$, Cauchy--Schwarz yields
\[
 4M^2u_{00}^2\le\frac{M^2\beta}{B_*}
                   \sum_X\mu_xd_xu_x^2.
\]
Multiplication by $q/(2M^2)$ bounds the endpoint term
$2qu_{00}^2$ by the right-hand sum. Substituting the definition
of $d$ proves \eqref{pl-weighted-U}.

Several reflection orbits can be treated together by the same
argument and a scalar quadratic estimate. We give the precise
certificate and its proof in Appendix~\ref{checks}. Thus the
entries of the proposed fields need only be rational numbers
satisfying explicit finite sums of inequalities.

\smhead{The middle degrees}
For $15\le n<2L$ it suffices to check the pairs $a\ge b$ with
\begin{equation}\label{pl-central-strip}
 (a-b)^2<\begin{cases}7n,&n<L,\\4n,&L\le n<2L.\end{cases}
\end{equation}
There are $2{,}214$ pairs in row 0 and $662$ in row 10.
The supplied exact certificates prove the scalar or weighted
projection test for each pair; their coverage is specified in
Appendix~\ref{checks}. Interchanging coordinates covers $a<b$.

We explain why all other pairs satisfy the maximum-reciprocal
form of \eqref{pl-col}. The finite integer binomial comparisons are
\[
 \begin{split}
 15\le n<104,\quad(a-b)^2\ge7n&\quad\Longrightarrow\quad p_{ab}\le1/84,\\
 48\le n<208,\quad(a-b)^2\ge4n&\quad\Longrightarrow\quad p_{ab}\le1/27.
 \end{split}
\]
They are checked after multiplication by $2^n$. For a multi-index
$i$ write $d_i=i_1+i_2$ and $\eta_i=i_1-i_2$. The weight profiles,
extended by their constant tails, satisfy
\[
 \vartheta(x_i+c)-h_i\ge\kappa/27,\qquad
 2\eta_i^2\ge4d_i\ \Longrightarrow\ x_i\ge c,\ h_i\le h_*,
\]
and $2\eta_i^2\ge7d_i$, $d_i<L$ imply $x_i\ge r_*$.
Here $(\kappa,r_*)=(34/25,13/5)$ in row 0 and $(1,17/20)$
in row 10. These are finite rational checks on the profiles.
The same data give
\[
 \kappa/27+\rho_-(r_*-c)\ge3/10,\qquad
 1-z_{ab}\ge1/20\quad(15\le n<L),
\]
and $(1+\kappa)(1-z_{ab})\ge1+\kappa/27$ for $n\ge L$.

If $(a-b)^2\ge gn$ and $i+j=(a,b)$, at least one of
$2\eta_i^2\ge gd_i$, $2\eta_j^2\ge gd_j$ holds, by
$(\eta_i+\eta_j)^2\le2(\eta_i^2+\eta_j^2)$.
Also $\vartheta(v+u)\ge\vartheta(v)+\rho_-u$ for $u\ge0$.
Thus every interior weight outside the central strip satisfies
$w_{ij}-1\ge q$, where $q=3/10$ for $15\le n<L$ and
$q=\kappa/27$ for $L\le n<2L$.
The maximum-reciprocal bound is sufficient whenever
\[
 c_0p_{ab}\le q,\qquad (1+c_0)(1-z_{ab})\ge1+q.
\]
These inequalities imply $z(1+p_{ab}/q)\le1-p_{ab}$.
For the first range take $c_0=25$ and use $25/84\le3/10$;
for the second take $c_0=\kappa$. This proves every off-strip
block from degree $15$ onward.

\smhead{All larger degrees}
For $n\ge2L$, one index of every interior pair has degree at
least $L$. Choose integer upper bounds $v_k(s)$ for
$1000/(w_{ij}-1)$ when the smaller-degree index has degree
$k<L$ and smaller coordinate $s$. They are symmetric and
increase towards the center. A constant suffices when both
degrees are at least $L$. The finite price table $P_k$, constant
beyond its listed range, satisfies
\begin{equation}\label{pl-price}
 \sum_{s=0}^k\binom Ls\binom L{k-s}v_k(\min(s,k-s))
 \le\binom{2L}kP_k.
\end{equation}
For $k<L$, the same mean bound holds with $L,L$ replaced by
$a,b$ whenever $a+b\ge2L$. For fixed total population, moving one element from
the larger population to the smaller increases the mean of a
symmetric function increasing towards the center. This follows
by pairing $s$ with $k-s$ and comparing the ratios of consecutive
binomial coefficients. To increase the total population, write
$\mathcal M(a,b)$ for the unnormalized sum. The identity
\[
 (a+b-k)\mathcal M(a,b)
 =a\mathcal M(a-1,b)+b\mathcal M(a,b-1)
\]
and the same identity for $\binom{a+b}k$ prove the assertion
by induction.

Put $p=2^{1-n}\binom nb$, $\delta=(n-2b)^2$, and
\[
 Q_k=\frac{4\binom nkK_b(k;n)^2}{4^n},\qquad
 \mathcal E=\frac2{4^n}\sum_{k=0}^n
       \binom nkK_b(k;n)^2P_{\min(k,n-k)}.
\]
The sum in \eqref{pl-col} is at most $\mathcal E/1000$.
Orthogonality and reflection give $Q_0=p^2$, $nQ_1=p^2\delta$,
and
\[
 Q_3\le\tfrac85Q_1\qquad(n\ge96,\ \delta\le5.9n).
\]
For the last bound square the identity
$(n-1)(n-2)K_b(3;n)=(\delta-3n+2)K_b(1;n)$.
The checked prices satisfy
\[
 P_0=P_1=0,\quad P_2\le M_*,\quad P_3\le P_*,\quad
 P_k\le M_*\ (k\ge4),\quad M_*\le P_*,\quad
 8P_*\le13M_*+5R_*.
\]
It follows that
\begin{equation}\label{pl-outer-moments}
 \mathcal E\le P_*p(1-p),\qquad
 \mathcal E\le M_*p(1-p)+R_*Q_1
 \quad(\delta\le5.9n).
\end{equation}
The parameters are
\begin{center}
\begin{tabular}{@{}crrrccc@{}}
\toprule
Row & $M_*$ & $R_*$ & $P_*$ & $\alpha$ & $c_*$ & $N$\\
\midrule
0 & $7725$ & $4336$ & $15262$ & $.114$ & $.093$ & $312$\\
10 & $4055$ & $2607$ & $8218$ & $.168$ & $.168$ & $96$\\
\bottomrule
\end{tabular}
\end{center}
Here the endpoint weights are
$z(p)=(1230000+1210000(1-p))/4410000$ in row 0 and
$z(p)=.46$ in row 10.

The elementary central-binomial bound
$(3j+1)\binom{2j}j^2\le16^j$ follows by induction.
Adjacent binomial comparisons show that
$p(n,b)[2(n+1)+(n-2b)^2]$ increases towards the center.
Consequently, for $n\ge96$,
\begin{equation}\label{pl-peak}
 p(2.1n+\delta)\le C(2.1n)
 \quad\hbox{if}\quad 4.05\le C^2(3\lfloor n/2\rfloor+1).
\end{equation}
In the displayed table this holds with $C=\alpha$ for $n\ge2L$
and with $C=c_*$ for $n\ge N$. Hence
$p(4n+\delta)\le4c_*n$ for $n\ge N$. The latter bound also
holds below $N$ outside $-21\le n-2b\le20$. Indeed there
$\delta\ge441$, and direct rational comparisons give
\[
 21\alpha\le40c_*,\qquad
 (\alpha-c_*)84N\le(40c_*-21\alpha)441.
\]
If $p>.047$, \eqref{pl-peak} forces $\delta\le5.9n$.
Since $4R_*c_*\le M_*(1-c_*)$, \eqref{pl-outer-moments} gives
\[
 \mathcal E\le M_*p(1-p)+4R_*p(c_*-p)
             \le M_*c_*(1-p).
\]
For $p\le.047$ use the first bound in \eqref{pl-outer-moments}.
The desired inequality is
\[
 z(p)\{1000(1-p)+\mathcal E\}\le1000(1-p)^2.
\]
After substitution of the upper bounds and division by $1-p$,
it suffices to prove the affine inequalities
\[
 \begin{aligned}
 z(p)(1000+.047P_*)&\le1000(1-p) &&(0\le p\le.047),\\
 z(p)(1000+c_*M_*)&\le1000(1-p) &&(0\le p\le c_*).
 \end{aligned}
\]
The two endpoint comparisons for each interval hold for the
listed rational constants.

Only the strip $208\le n<312$ remains for row 0. For each
of these $104$ degrees the exact check uses the $22$ values
$b=\lfloor n/2\rfloor-10,\ldots,\lfloor n/2\rfloor+11$;
these cover the strip and include one redundant boundary value.
The recurrence
\[
 (n-k)K_b(k+1;n)=(n-2b)K_b(k;n)-kK_b(k-1;n)
\]
evaluates the finite excess over the constant price. Thus there
are $2{,}288$ scalar comparisons. Row 10 has $N=2L=96$ and
needs none. These estimates prove \eqref{pl-block} at every
degree. Working first with finite sequences and passing by
continuity proves \eqref{pl-rescale} and completes the planar
argument.

\endgroup

\section{Line estimates}\label{sec:line}
There are two uses of the fact that after a closest Gaussian
has been put at $G_1$, the first two positive Hermite degrees
of $v$ vanish. The three-copy projection estimates the sixth
moment, while the two-copy planar projection applied to
$v\otimes v$ gives information on the mixed norm.
We prove \eqref{eq:lineV} alongside an estimate for the planar fourth
moment of $v\otimes v$ needed for \eqref{eq:mixed}. Write $m=m_1(v)=1-u$.
\smhead{An initial overlap}
If $V<.104$, then $m>.4$. Indeed, use the projections $P_k$ and
numbers $C_k$ of the planar argument with $v$ in place of $g$, so
$C_2=1$ by permutation symmetry and $C_3=1-V$.
For $k=3,4,5$ the proof of \eqref{pl-rat} works on the real sphere
with $u_k=(3k+2)/k^3$. The conditional expectation
now has eigenvalue $\E(r+iLZ)^n$ at degree $n$, by the same leading
coefficient calculation, with $r=-1/k$, $L^2=1-r^2$ and $Z$ a
coordinate on the unit sphere in $\R^{k-1}$. The first two values
for $n>0$ are negative, the third equals $u_k$, and for $n\ge4$
the modulus is at most
$\E(r^2+L^2Z^2)^2=u_k$ using
$\E Z^2=1/(k-1)$ and $\E Z^4=3/(k^2-1)$.
In the first frame formula of \eqref{pl-frame} the center contributes
$1/k$ and the radial shape before integrating in $a$ is now
$(k-1)/2$ in place of $k-1$. Thus
$\int|\ip v\gamma|^{2k}\dd\nu=2C_k/(k(k-3))$ for $k>3$,
with $dy\,d\xi/(2\pi)$ in the line displacement variables.
Consequently
\[
 m\ge\frac59\frac{C_6}{C_5}
 \ge\frac59\left(1-\frac V{\prod_{k=3}^5(1-u_k)}\right)
 =\frac59(1-5V/2)>.4 .
\]

\smhead{A three-coordinate estimate}
Use the normalized Cartesian Hermite basis, writing $h_\nu$ for
the coefficient at a multi-index $\nu$. Let $\Pi$ be the
three-copy projection on the line. Call an index
forbidden if one of its entries is $1$ or $2$. For any $h$ vanishing
on the forbidden Hermite indices we claim
\begin{equation}\label{eq:both}
 \|(1-\Pi)h\|_2^2\ge\sum_\nu d_\nu |h_\nu|^2.
\end{equation}
Put $H=2/5$, $B=33/2$ and
\[
 (x_3,x_4,x_5,x_6,x_7,x_8,x_9)
 =(2/9,.29,.36,.26,.37,.40,.36),\qquad x_j=H\quad(j\ge10).
\]
For permutations of $(j,0,0)$ and $(i,j,0)$, $i,j\ge3$, take
$d_\nu=x_j$ and $B(H-x_i)(H-x_j)$ respectively. All other weights are zero.

Set $q_\nu=1$ on forbidden indices and $q_\nu=-d_\nu/(1-d_\nu)$
elsewhere. In Bargmann variables it suffices to prove that for every
homogeneous invariant polynomial $p=\sum c_\nu X^{\nu_1}Y^{\nu_2}Z^{\nu_3}$
of degree $n$,
\[
 \sum_\nu q_\nu\,\nu!\, |c_\nu|^2\ge0.
\]
Indeed this says that the sum of $\nu!\,|c_\nu|^2/(1-d_\nu)$ over
allowed indices is at most $\|p\|_2^2$. Apply weighted Cauchy--Schwarz
to $\ip h{\Pi h}$.

For $n\ge19$ only pure powers have negative weight, equal to $-2/3$.
We bound each by the nearby forbidden coefficients.
Write $c_{ij}=c_{(n-i-j,i,j)}$ and abbreviate
\[
 (A,b,c,x,d,k,v,w)=(c_{00},c_{10},c_{20},c_{11},c_{30},c_{21},c_{31},c_{22}).
\]
The polynomial is symmetric and invariant under rotations fixing
$(1,1,1)$. Thus
\[
 ((Y-Z)\partial_X+(Z-X)\partial_Y+(X-Y)\partial_Z)p=0 .
\]
Comparing the coefficients with $(Y,Z)$ exponents $(1,0),(2,0),(2,1)$ gives
\[
 nA=b+2c-x,\quad 3d=(n-1)b+k-x,\quad
 2w-3v=(n-2)(c-x)-3d+2k .
\]
Eliminate $d$ and combine with the first identity to obtain
\[
 2n^2 A=(3n-1)b+(3n+2)c-(n+3)x-k-3v+2w .
\]
With $(n)_j=n!/(n-j)!$ locally, the contribution from these forbidden
coefficients and their reflections in $Y,Z$, divided by $n!$, is
\[
 E=\frac{2|b|^2}{n}+\frac{4|c|^2+|x|^2}{(n)_2}
 +\frac{4|k|^2}{(n)_3}+\frac{12|v|^2+4|w|^2}{(n)_4}.
\]
Cauchy--Schwarz yields
\[
 4n^4|A|^2\le \tfrac n2(10n^3+33n-39)E\le 6n^4 E .
\]
Hence $E\ge2|A|^2/3$. The three sets of coefficients are disjoint
since the distinguished exponent is at least $n-4$. Adding the three
bounds proves the claim.

It remains to check $3\le n\le18$, since lower degrees are immediate.
An invariant polynomial depends only on the sum and the squared
relative radius, so a basis is
$(X+Y+Z)^{n-2j}(XY+YZ+ZX)^j$, $0\le j\le n/2$.
If $r_\nu$ is the row of ordinary coefficients at $\nu$ in this basis,
form $\sum_\nu q_\nu\nu!\,r_\nu^*r_\nu$.
For example, in degree three write
$p=c(X+Y+Z)^3+d(X+Y+Z)(XY+YZ+ZX)$. The form in question is
\[
 -\frac{36}7|c|^2+12|3c+d|^2+|6c+3d|^2
 =21\left|d+\frac{18}7c\right|^2 .
\]
This accounts for the choice $x_3=2/9$, which cannot be increased
in this test. The remaining fifteen forms have positive pivots
throughout, by the rational square completions in
\texttt{line/blocks.py}. The largest matrix has size ten.

\smhead{The four-coordinate estimate}
For the two-copy planar projection $\Pi$, suppose again that $h$
has no Hermite terms with an individual index $1$ or $2$. We claim
\begin{equation}\label{eq:four}
 \|(1-\Pi)h\|_2^2\ge\tfrac38\sum_{\nu\text{ pure}} |h_\nu|^2 ,
\end{equation}
where a pure index has just one nonzero entry of size at least three.
As above, it suffices to show that on the range of $\Pi$ the forbidden
indices carry at least $3/5$ times the mass of the pure indices.
We prove this by looking only at terms of degree one or two in a
whole plane when the total degree $n$ is at least five.

Use circular Bargmann coordinates $(X,Z)$ in the first plane and $(Y,W)$
in the second. Group terms by degrees $a,b$ in $(X,Y),(Z,W)$, where
$a+b=n$. In this block an invariant polynomial is a linear combination of
\[
 (X+Y)^{a-k}(Z+W)^{b-k}(X-Y)^k(Z-W)^k .
\]
This follows since relative rotations multiply the two difference
coordinates by opposite phases. Set $X=Z=1$, $Y=u$, $W=-u$.
Every term becomes $(1+u)^a(1-u)^b$. Hence if the coefficient of
$X^aZ^b$ is $H$, the coefficients at $u,u^2$ are
$H(a-b)$ and $H((a-b)^2-n)/2$.

Let $E_{ab}=a!b!|H|^2$ and let $B_{ab}$ be the squared norm of the terms
of total degree one or two in $(Y,W)$ in this block.
The coefficient functional at $u^j$ has squared norm
$\sum_{i+l=j}\binom ai\binom bl/(a!b!)=\binom nj/(a!b!)$ in degree $j$.
Consequently, with $t=(a-b)^2/n$,
\[
 B_{ab}\ge E_{ab}\left(t+\frac{((a-b)^2-n)^2}{2n(n-1)}\right)
 \ge \frac{1+t^2}{2}E_{ab}.
\]

To return to Cartesian coordinates take any unit vector in the span
of the two normalized pure powers in the first plane. Its squared
coordinates in the circular basis are a mixture of the binomial laws
$2^{-n}\binom na$ conditioned on even and odd $a$. Indeed the two
pure powers have coefficients $2^{-n/2}\sqrt{\binom na}$ differing
by $(-1)^a$ up to a fixed phase. For either parity,
$\E t=1$ and $\E t^2=3-2/n$, as without conditioning since $n>4$
and the alternating binomial sum kills polynomials of degree below $n$.
Thus
\[
 \E\frac{2}{1+t^2}\le\E\frac{17-8t+t^2}{8}\le\frac32 ,
\]
where the first inequality reduces to $(t^2-4t+1)^2\ge0$.
Weighted Cauchy--Schwarz therefore bounds the squared pairing with
this vector by $\frac32\sum_{a+b=n} B_{ab}$. Take the supremum
over unit vectors. The two planes use disjoint forbidden terms
since $n\ge5$, which proves even the constant $2/5$ in these degrees.

For $n=3,4$ all allowed terms are pure. The compression of $\Pi$
to pure powers has absolute row sum at most
\[
 2\E_\theta\cos^{2n}(\theta/2)
 +2\mathbf1_{\{n\ {\rm even}\}}\E_\theta(\tfrac12\sin\theta)^n
 =\frac{2\binom{2n}n+2\mathbf1_{\{n\ {\rm even}\}}\binom n{\lfloor n/2\rfloor}}{4^n}.
\]
Indeed, rotating the difference through $\theta$ while fixing the center
gives first row
$\cos^2(\theta/2),\allowbreak\sin^2(\theta/2),\allowbreak
\pm\tfrac12\sin\theta,\allowbreak\mp\tfrac12\sin\theta$
up to order. Its pure-power entries are the $n$th
powers of these coefficients. The bounds are $5/8,19/32$, completing
\eqref{eq:four}.

\smhead{Summing the three-coordinate estimate}
Normalize a closest Gaussian of $v$ to $G_1$. Then $v_1=v_2=0$
in Hermite coordinates. With $z=\sum_{j\ge3}(H-x_j)|v_j|^2$ and
$a=H-2/9$, \eqref{eq:both} applied to $v^{\otimes3}$ gives
\[
 V\ge 3m^2(Hu-z)+3Bm z^2,\qquad 0\le z\le au .
\]
Suppose $V<.104$, so $m>.4$. Up to $m_0=2Ba/(1+2Ba)>.844$
the minimum is $p(m)=1.2m^2(1-m)-m^3/22$. This is concave for
$m\ge.4$ and exceeds $.104$ at $.4,.844$, hence $m>.844$.
For $m\ge m_0$ the minimum is
$u(2m^2/3+3Ba^2mu)\ge2u/3$, since $3Ba^2m_0>2(1+m_0)/3$.
Concavity between $.844$ and $m_0$ gives the same bound there.
This proves \eqref{eq:lineV}.

\section{The mixed line norm}\label{sec:mix}
It remains to prove \eqref{eq:mixed} of Proposition~\ref{line}.
Write $m=1-u$ as before, and put $a=v\otimes v$.
For $u\ge.156$, the best squared Gaussian overlap of $a$ is
$(1-u)^2$ since the optimal width can be used twice.
Proposition~\ref{planar} gives $D(a)\ge .439(1-.844^2)$,
which suffices by \eqref{eq:inter}.

\smhead{The endpoint for a variation}
Keep a closest Gaussian at the ground and $m=1-u$.
The four-coordinate estimate \eqref{eq:four} gives
$D(a)\ge(3/8)4m^3u$. This and \eqref{eq:inter} suffice for
$1-\sqrt{.75}\le u\le.156$. Indeed $1-k(1-3m^3u/2)$ exceeds
both $.46u$ and $.024+.25u$ on $[2/15,.156]$ by their Bernstein
coefficients.
For smaller $u$ the interpolation loss in \eqref{eq:inter}
prevents us from arguing this way all the way down to zero.
We will start with the estimate at $z=1/4$ below and integrate
a differential inequality back towards the Gaussian.
The case $u=0$ is clear. For $0<1-m^2\le1/4$ write
\[
 a(z)=\sqrt{1-z}\,G_2+\sqrt z\,h,\qquad
 h=(a-mG_2)/\sqrt{1-m^2},\qquad a=a(1-m^2).
\]
The vector $h$ has unit norm, zero ground coefficient and each coordinate
index is zero or at least three. Its squared mass with just one active
coordinate is $2m/(1+m)$. Again \eqref{eq:four} gives
\[
 D(a(z))\ge \tfrac34(1-z)z\,\frac{2m}{1+m}.
\]
At $z=1/4$, \eqref{eq:inter} with $m\ge\sqrt{.75}>.866$ gives
$\mathcal J(a(z))\le .9356$.

\smhead{The Gaussian weight}
Put $Y=h_\theta/G_2$, $R=\E_X|Y|^2$, $M=\E_\theta R$ and
$\ell=\tfrac73\Re\E_X Y$, with spatial probability $G_2^p\dd X/J_2$.
Let $\omega^2$ be the squared mass of $h$ in even total degrees. Then
\begin{equation}\label{eq:R}
 M\le .36-.038\omega^2,\quad \E_\theta R^2\le .30,\quad
 \|\ell\|_2\le .229\omega,\quad \|\ell\|_\infty\le .41 .
\end{equation}
For the first bound use the planar polar basis from the proof of
Proposition~\ref{gaussian}. With $q=3/5$ the matrix of the weight
in absolute angular order $l$ is
\[
 W_l(n,m)=\sum_{j=0}^{\min(n,m)}
 \sqrt{\binom nj\binom mj\binom{n+l}{j+l}\binom{m+l}{j+l}}\,
 q^{2j+l}(1-q)^{n+m-2j}
\]
by Laguerre scaling. Time averaging keeps the diagonal
$\ip{\beta_n}{\beta_{n+l}}$, where $\beta_n$ is binomial with $n$
trials and probability $.4$. For degrees three and four the two
allowed Cartesian modes have diagonal $.36,.312$, respectively, and
off-diagonal $0,.0096$ by Gaussian integration. For degree $2n+l\ge5$
and $n\ge3$ use convolution contraction and
$\|\beta_3\|^2=.32032$. For $n=2,l=1$ use Cauchy--Schwarz, giving
less than $.36$. For $n=2,l\ge2$ convolve $\beta_4$ with $\beta_{l-2}$
and use $\sum_j\beta_4(j)\beta_2(j+i)\le .26784$ for every $i\ge0$
by checking $i=0,1,2$. For $n=0,1$ the entries are $q^l$ and
$q^l(.36+.16(l+1))$. This proves the first bound.
Only the radial coefficients of degree $2j$ contribute to the mean
of $Y$, with multiplier $.4^j$ for $j\ge2$. Thus
$\|\ell\|_\infty\le (7/3)(\sum_{j\ge2}.4^{2j})^{1/2}<.41$.
At degree four each allowed Cartesian mode has squared mean $.0096$.
Time orthogonality gives $\|\ell\|_2^2\le(49/18)\cdot.0192\omega^2$.

For the second moment of $R$ use convexity to work in a single angular
frequency, since the weight is radial. In the tensor square, time
integration fixes $H$, the sum of radial indices. With
$h_l=\max(0,2-l)$ the matrix is
\[
 [W_l(n,m)W_l(H-n,H-m)]_{h_l\le n,m\le H-h_l}.
\]
We have enlarged the set of allowed indices. Along with all
modes of degree at least three this includes $(l,n)=(2,0)$. At $N=2H+2l\le20$ the row sums are below $.29$ by direct
substitution, rounding the square roots of the binomial products
up in units of $10^{-10}$. At $N\ge21$ use the whole degree $N$
space in four coordinates. The same Laguerre scaling with parameter
$j+1$ gives eigenvalues, $2a+j=N$,
\[
 q^j\sum_i\binom ai\binom{a+j+1}i q^{2a-2i}(1-q)^{2i}
 \le q^{-1}\E_\theta|q+(1-q)e^{i\theta}|^{N+1}
 \le q^{-1}\|\beta_{11}\|_2^2<.30
\]
by taking the constant term of the two binomial expansions. This
proves \eqref{eq:R}. Boundedness of the spatial weight justifies
passage from finite expansions.

\smhead{Differentiating the moment}
For $z=x+iy$ we use
\begin{equation}\label{eq:scalar}
 \Rea\big((1+z)|1+z|^{4/3}\big)
 \le 1+\tfrac73x+\tfrac{14}9x^2+\tfrac23y^2
       +\tfrac{14}{81}|z|^3+\tfrac1{36}|z|^{10/3}.
\end{equation}
To verify it, first use the signed cubic
$14x^3/81+2xy^2/9$ in place of $14|z|^3/81$.
For $x\ge-1$, concavity in $y^2$ gives an upper bound of
$(1+x)^{7/3}+(2/3)(1+x)^{1/3}y^2$. Use the cubic Taylor polynomial
of the first term and the tangent line for the second power at $x=0$.
For $x<-1$, put $u=-1-x$ and $a^2=u^2+y^2$.
Subtracting the signed polynomial through degree three from the
quantity on the left and multiplying by $81$ gives
\[
 u(18a^2-4u^2-81a^{4/3})-84u^2-36y^2-21u-4.
\]
Discard the last four terms. Dividing by $81a^{10/3}$ and maximizing
first over $a^{-1/3}\ge0$ and then over $u/a\in[0,1]$ gives at most
$2(14/243)^{3/2}<1/36$. Use $a\le|z|$. Finally the signed cubic divided
by $|z|^3$ is $(18t-4t^3)/81$, $t=x/|z|$, with maximum $14/81$.

Put $s=z/(1-z)$ for the real parameter of $a(z)$ and set
\[
 Q_1=\E_X\Re((1+\sqrt s Y)|1+\sqrt s Y|^{4/3}),\qquad
 B_1=1+\sqrt s\,\ell+s(10R/9+4\Re\E_XY^2/9).
\]
The quadratic part is nonnegative, so $B_1\ge.76$.
The time frequencies of $Y$ are strictly negative, giving
$\E B_1=1+10sM/9$ and $\|\Re\E_XY^2\|_2^2\le.15$. Hence
\[
 \|B_1\|_{3/2}\le\E B_1+.28\Var B_1
 \le 1+s\left[\tfrac{10}9M+
 .28\left(.229\omega+\sqrt s\left(
 \tfrac{10}9\sqrt{.30-M^2}+\tfrac49\sqrt{.15}\right)\right)^2\right].
\]
For the first inequality the remainder after subtracting the tangent
to $t^{3/2}$ at $\mu=\E B_1\ge1$ is
$(t-\mu)^2(\sqrt t+\sqrt\mu/2)/(\sqrt t+\sqrt\mu)^2$.
Take expectations and apply concavity of the power $2/3$.
The bracket increases in $M\le.36$ by differentiation. At
$M=.36-.038\omega^2$ the innermost sum is at most
$.632+.037\omega^2$ by concavity in $\omega^2$. Thus for $s\le1/3$
the bracket is at most
\[
 .4-.042\omega^2+.28(.251\omega+.632\sqrt s)^2\le .4+.194s
\]
by completing the square.

By \eqref{eq:inter},
$\|\E_X|Y|^p\|_{3/2}=\mathcal J(h)^{2/3}\le(125/108)^{1/3}<1.05$.
Interpolation gives
$\|\E_X|Y|^3\|_{3/2}\le .30^{1/8}1.05^{3/4}<.90$.
Using \eqref{eq:scalar} now yields
\[
 \|(Q_1)_+\|_{3/2}\le R_1(s)
 :=1+s\big(.4+.194s+.156\sqrt s+.0292s^{2/3}\big).
\]
For clarity, differentiating the fifth power of the spatial
norm in the direction $G_2$ gives
\[
 \frac15 D\mathcal J(a(z))[G_2]
 =(1-z)^{7/6}\E_\theta\left[
 \left(\frac{\|a(z)_\theta\|_p}{\|G_2\|_p}\right)^{5-p} Q_1
 \right].
\]
The differentiation is justified by continuity of the linear map
into $L^5_\theta L^p_X$ in \eqref{eq:inter} and differentiability
of the fifth power of this mixed norm. H\"older's inequality gives
$D\mathcal J(a(z))[G_2]/5\le(1-z)^{7/6}\mathcal J(a(z))^{1/3}R_1(s)$.
By homogeneity and $2za'(z)=a(z)-G_2/\sqrt{1-z}$,
$L(z)=\mathcal J(a(z))^{2/3}$ satisfies
\[
 zL'(z)\ge\tfrac53\big(L(z)-(1-z)^{2/3}R_1(s)\big).
\]

\smhead{A polynomial comparison}
Set
\[
 g(z)=.47-3.2z+11.3z^2-13z^3,\qquad H(z)=1-zg(z).
\]
We claim $L\le H$ throughout $0<z\le1/4$. At $1/4$ this follows
from $H(1/4)^3>.9356^2$. It suffices to check
\begin{equation}\label{eq:barrier}
 z(2g(z)-3zg'(z))\le5\big(1-(1-z)^{2/3}R_1(s)\big),
\end{equation}
since then $(L-H)z^{-5/3}$ is nondecreasing.
By weighted AM--GM, $3s^{2/3}\le\sqrt{2s}+2s$.
Also $(1-z)^{-1/2}\le1+5z/8$ by convexity and the endpoints.
Hence
\[
 R_1(s)\le1+s\big(.4+.17\sqrt z(1+5z/8)+.214s\big).
\]
Replace $(1-z)^{2/3}$ by its upper Taylor bound
$1-2z/3-z^2/9-4z^3/81$. After these substitutions, multiply
the difference in \eqref{eq:barrier} by $(1-z)^2/z$ and put
$z=X^2$. The resulting degree-eleven polynomial has positive
Bernstein coefficients on each eighth of $[0,1/2]$.

Finally put $z=u(2-u)$, so $a(z)=v\otimes v$. Then
\[
 1-\delta=L(z)^{3/2}\le H(z)^{3/2}
 \le 1-\max\{.46u,b(u)\}.
\]
For the last inequality check $(1-d(u))^2-H(z)^3\ge0$ for
$d(u)=.46u$ on $[0,.135]$, and for the three successive lines of
$b$ on the intervals with endpoints $0,14/495,2/41,.135$.
After removing a factor $u$ on intervals starting at zero,
the Bernstein coefficients are positive without subdivision.
The rational checks are in \texttt{line/variation.py}. This proves
Proposition~\ref{line}.

\appendix
\section{The finite computations}\label{checks}

All terminating decimals in the proof are exact. The supplied tables
give proposed rational weights and parameters. Only the inequalities
they satisfy enter the argument. The estimates beyond the finite
ranges are proved in the text; no truncation of a maximizer is used.

\subsection*{The final parameter comparisons}\label{checks-final}
\smhead{Common verification}
We describe the checks in \texttt{final/tests.py}. In both tables
the endpoints for $t,s$ are integers in units of $10^{-5}$, and the
parameters are integers in units of $10^{-6}$. The program verifies
coverage, parameter restrictions and the sign conditions used in each
test. For $T$, substitute $y=z^3$, subtract the tangent at one and
divide by $(z-1)^2$. Check this polynomial and its reciprocal by
rational Bernstein tests on $[0,1]$, and $T'(1)>0$ separately.

Subtract the tested quantity with $K$ replaced by $.999999$.
This strengthens the numerical test only. It gives no uniform gap
for general non-Gaussian inputs, since we have already used criticality. The function
$(1+t^2)^{1/3}$ is convex for $0\le t\le.562$, so use its tangent
at the midpoint of the interval as a lower bound, also when multiplied
by a fixed $m^{-1/3}$. Clear positive denominators. To verify strict
positivity of a polynomial on an interval, write $t$ as the midpoint
plus the half-length times $z$ and compare the constant coefficient
with the sum of absolute values of the others, using 100-bit real balls.

\smhead{Equal weights and Gaussian replacement}
The table \texttt{Large\_Deficit.json} partitions $[0,.562]$ into
140 intervals. The entries after the endpoints are
\[
 u_0,\quad (a,\beta,j,q_0,q_1,p_0),\qquad (a',\beta',\lambda,\eta).
\]
Use the first row of Lemma~\ref{centering} and $q_0=q_1$.
The last tuple is for \eqref{test2} when $u_0>0$, checking both
endpoints in $1/m$ by convexity.

For $D\ge.145$ the resulting comparisons have the form
$J_*-B_*D+X_*x<0$ with $B_*>0$, $X_*\ge0$. By
Proposition~\ref{schmidt} use
$x\le\min(1/2,(D+1.5t^4)/(2t^2w))$. Before the crossing
$D=t^2-t^4/2$ this gives an affine function of $D$, decreasing
thereafter. Test $.145$ and the crossing when needed. A bound valid
alone may also be used if the resulting function decreases.
For $D<.145$ and $u\ge.156$ the same first tuple works on all
97 intervals meeting $(.218,.562]$. Use either bound on $x$
throughout and check both endpoints $.439(1-.639w)$ and $.145$
by \eqref{eq:near} and affinity in $D$.

\smhead{Two arcs}
Here \texttt{Small\_Deficit.json} partitions $[.218,.562]$ into
87 intervals, each with a partition of $[0,1]$ in $s$. For each
rectangle use the parameters
\[
 (a,\beta,j,q_0,q_1,p_0),\qquad(\lambda,z,b_2,b_1).
\]
Use the second row in Lemma~\ref{centering} for intervals starting
below $.42$ and the third row for the rest.
On each rectangle $[t_0,t_1]\times[s_0,s_1]$ use $S(t_1)$ and
$\phi=\pi/2+2\arctan s_0$.
Insert \eqref{arc} in \eqref{eq:combined}.
Both $x_d$ increase weakly in $s$, so $B_d$ is bounded below at
$s_1$. The contribution quadratic in $\lambda$ to $N_d^2$ equals
\[
 \lambda^2\left(1-Z_d^2(1+dx_d^2/2)\right)
\]
and is bounded above at $s_1$. For the other terms sum from $n=2$
to $18$, using the two endpoint bounds for $Z_d$ and $x_d$ according
to sign. With $u_*=\sum_{j\in \mathcal I_d}u_j$, $r=\max_{j\in \mathcal I_d} r_j$
and $x=x_d(s_1)$ the omitted terms are at most
\[
 \frac{u_*^2r^{38}}{19^2\pi^2(1-r^2)}
 +\frac{2\lambda u_*(rx)^{19}}{19\pi(1-rx)}.
\]
At $s_1=1$ we always take $\lambda=0$.

Bound $\sqrt{1-y_d}$ below by a chord on the interval for $y_d$
in \eqref{eq:near} and the line restriction, with endpoints
$[1-.639(1+t_1^2),.145/c]$ for $d=2$, and $[0,.156]$ for $d=1$.
Bound $\sqrt{y_d}$ above by $(b+y_d/b)/2$ with a positive $b$
chosen in the script. Thus the contribution of $y_2$ in the upper
bound is affine and nondecreasing, so we use $y_2=D/c$.
For the pair $(V,y_1)$ it suffices to check $(0,0)$ and $(.104,.156)$
since the coefficient of $V$ with $y_1$ held fixed is nonpositive.

The remaining expression is affine in $D,x$ for fixed $t$.
We may use any one of the three
upper bounds in Proposition~\ref{schmidt} throughout, testing the endpoints in $D$.
Alternatively use the last two together, testing also their crossing
\[
           (D,x)=\frac{(27t^4,21t^2)}{10+28t^2}.
\]
Clear positive denominators before the polynomial checks in $t$.
With 696 parameter tuples and further bisection in $s$, all 2500
rectangles pass.

\subsection*{The planar certificates}

The two-row argument has the following finite ranges.
We count only $a\ge b$; the reflected pairs follow by symmetry.
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Calculation & Row 0 & Row 10\\
\midrule
Nonempty blocks with $a+b\le14$ & $61$ & $61$\\
Central pairs in \eqref{pl-central-strip} & $2{,}214$ & $662$\\
Outer scalar comparisons & $2{,}288$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
The middle ranges are $15\le a+b<208$ and $15\le a+b<96$,
respectively. Row 0 partitions into $192$ weighted projection certificates,
$529$ certificates with one exceptional orbit, $54$ with several
exceptional orbits, $859$ scalar column sums on the full grid, and
$580$ scalar column sums grouped by total degree. These are
disjoint lists of pairs, not intervals of degrees. Row 10 has
$481$ scalar cases and $181$ remaining weighted projection
certificates. The source checks equality of the lists with the
sets defined by \eqref{pl-central-strip}; the counts alone are
not used as a coverage argument. The outer strip is
$208\le a+b<312$ in row 0. Every larger degree, and every
degree at least $96$ in row 10, is covered by the uniform argument.

The rational row weights and the corrections are specified in
\texttt{HermiteRows.lean}. The pair lists and their certificates
are assembled in \texttt{Coverage65.lean},
\texttt{Finite57MiddleRow0.lean} and
\texttt{Finite42MiddleRow10.lean}. The reciprocal majorants and
price tables for the outer argument are in
\texttt{OuterPlan0.lean} and \texttt{OuterPlan10.lean};
\texttt{OuterFinish.lean} combines their finite and uniform bounds.
These files are in the public repository identified in Appendix~\ref{formal}. The integer
scale in the middle calculations is $S=10^{21}$. Slopes are
rounded after multiplication by $10^{15}$ and weights are stored
at scale $10^6$, so their products have scale $S$. Intercepts
and diagonal corrections have that same scale. The reciprocal
rounding is $\lfloor S^2/j\rfloor+1$, including when the division
is exact.

\smhead{Several exceptional orbits}
We give the promised extension of \eqref{pl-one-orbit}.
Use the grid, measure, operator and space $\mathcal U$ from
Section~\ref{sec:plane}. Let $\chi_0,\chi_e$ be indicators of
distinct reflection orbits, with representatives $r_0,r_e$ and
masses $m_e=\sum_x\mu_x\chi_e(x)$. Choose nonnegative charges
$q_e$, positive $M,B_*,A_x,d_x$, and fields with residuals
\[
 H=M\chi_0+\sum_eP_e\chi_e-Lv_0,\qquad
 G_e=M\chi_e-Lv_e.
\]
Assume
\[
 B_*\mu_x\le A_xd_x,\qquad
 d_x+F_x=S+q_0\chi_0(x)+\sum_e q_e\chi_e(x).
\]
Write $\ip vw_A=\sum_x A_xv_xw_x$. The sufficient finite
conditions are, for positive $\beta_0,\beta_e$ and nonnegative
$t_e,\varepsilon_e$,
\begin{align}
 q_e\beta_e&\le B_*m_e \quad\hbox{(including $e=0$)},\notag\\
 B_*\ip{G_e}{G_e}_A&\le t_eM^2\beta_e,
 &8\sum_e t_e&\le7B_*,\notag\\
 8(\ip{G_e}H_A-M\beta_eP_e)^2
   &\le\varepsilon_eM^2\beta_e,\label{pl-mixed-cert}\\
 \ip HH_A+\sum_e\varepsilon_e
   &\le M^2\beta_0+\sum_e\beta_eP_e^2.\notag
\end{align}
All these tests are inequalities between rational numbers.

To prove sufficiency we use a real Hilbert space estimate. If
$b_0,b_e>0$ and
\[
 \sum_e\frac{\|g_e\|^2}{b_e}\le\frac78,
 \qquad
 \|h\|^2+8\sum_e\frac{(\ip{g_e}h-b_ep_e)^2}{b_e}
 \le b_0+\sum_e b_ep_e^2,
\]
then, for every $x$,
\begin{equation}\label{pl-scalar-hilbert}
 \frac{(\ip hx-\sum_e p_e\ip{g_e}x)^2}{b_0}
 +\sum_e\frac{\ip{g_e}x^2}{b_e}\le\|x\|^2.
\end{equation}
Indeed put $f=\ip hx-\sum_e p_e\ip{g_e}x$, $t=f/b_0$
and $y=x-th$. Cauchy--Schwarz gives
$\sum_e\ip{g_e}y^2/b_e\le(7/8)\|y\|^2$.
Apply $(r+s)^2\le(8/7)r^2+8s^2$ to
\[
 \ip{g_e}x-tb_ep_e
 =\ip{g_e}y+t(\ip{g_e}h-b_ep_e).
\]
After summing and expanding, the second hypothesis gives
$\sum_e\ip{g_e}x^2/b_e\le\|x\|^2-2tf+t^2b_0$,
which is \eqref{pl-scalar-hilbert}.

Apply this estimate in the $A$-weighted space with
$h=H$, $g_e=G_e$, $b_e=M^2\beta_e$, $p_e=P_e/M$ and
$x_x=\mu_xu_x/A_x$. Self-adjointness and $Lu=0$ identify
the functionals in \eqref{pl-scalar-hilbert} as
$Mm_0u(r_0)$ and $Mm_eu(r_e)$. Multiplication by $B_*$,
the first inequality in \eqref{pl-mixed-cert}, and
$B_*\mu_x\le A_xd_x$ show
\[
 q_0m_0u(r_0)^2+\sum_e q_em_eu(r_e)^2
 \le\sum_x\mu_xd_xu_x^2.
\]
The split identity for $d+F$ proves \eqref{pl-weighted-U}.

\smhead{Independent computational reproduction}
The archive \texttt{Strichartz\_Verification.zip} contains eight
Python programs. Seven check the other finite inequalities in the
paper. The planar program independently verifies the same two row
estimates by an earlier, larger matrix calculation. Its counts
therefore differ from those of the shorter certificates above.
The runner selects only rows 0 and 10. All eight programs passed
a fresh run on January 1, 2027, using Python~3.14.7,
\texttt{python-flint}~0.9.0 and NumPy~2.6.0. The complete output
is included as \texttt{verification.txt}.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}p{.33\linewidth}p{.62\linewidth}@{}}
\toprule
Program in \texttt{cert/} & Finite assertions\\
\midrule
\texttt{schmidt/check.py}
& The tangent inequality and the three polynomials in
Proposition~\ref{schmidt}.\\[3pt]
\texttt{line/multiplier.py}
& Lemma~\ref{weight}: Hermite indices $1$--$79$, the endpoint at
$80$, and $601$ values of $X^{1/3}$ with $128$ intervals in $\nu$.\\[3pt]
\texttt{final/tests.py}
& Lemma~\ref{centering}, the comparisons on $140$ intervals,
and the arc test on $2{,}500$ rectangles.\\[3pt]
\texttt{gaussian/overlap.py}
& Section~\ref{sec:ga}, including \eqref{ga-mom} on $100$
masses, $1{,}206$ angular triples and $114$ further degree triples.\\[3pt]
\texttt{gaussian/projection.py}
& The line concentration bound, $239$ matrices for $1\le N<30$,
and the higher-degree and planar-factor bounds.\\[3pt]
\texttt{planar/}\newline\texttt{Check\_Planar\_Stability.py}
& The seed correlation bound for $1\le N<240$, row constants,
and an independent verification of the two-copy forms for rows
0 and 10.\\[3pt]
\texttt{line/blocks.py}
& The sixteen rational quadratic forms of degrees $3$--$18$
in \eqref{eq:both}.\\[3pt]
\texttt{line/variation.py}
& The row sums for \eqref{eq:R}, the differential inequality,
\eqref{eq:barrier}, and the four affine comparisons.\\
\bottomrule
\end{tabular}
\end{center}

In the independent planar calculation, $2{,}172$ middle blocks
use weighted matrix tests and $10{,}972$ use the scalar bound.
For $2L\le n<1944$, $16{,}952$ cases use a degree maximum and
$1{,}074$ use the full reciprocal sum; the others use the maximum
reciprocal bound. The comparison
$54\binom{1944}{972}<2^{1944}$ and monotonicity of the normalized
central binomial coefficient treat the rest. This larger cutoff
belongs only to this alternative reproduction. It is unnecessary
in the shorter outer proof in the text.

For completeness, its weighted matrix test approximates
$\operatorname{diag}(w^{-1/2})Z$ by an integer array $B/M$,
where $M=2^{30}$. Rotation factors, products and reciprocal square
roots are rounded using integers. The checked weight bounds and
the rounding estimates give a Frobenius error at most $E/M$,
where $E=4(1+\lfloor\sqrt{(a+1)(b+1)(b+1)}\rfloor)$.
An integer congruence makes $(M-E)^2I-B^\top B$ strictly
diagonally dominant with positive diagonal. This proves
$\|B/M\|<1-E/M$ and hence the required norm bound.
Floating point arithmetic proposes the congruence; the integer
inequalities certify it. The checker also verifies the bounds
needed for its fixed-width integer operations.

\smhead{Scalar arithmetic}
A Bernstein test maps an interval affinely to $[0,1]$.
For $P(x)=\sum_{j=0}^n a_jx^j$, the coefficients in the basis
$\binom ni x^i(1-x)^{n-i}$ are
$\sum_{j\le i}a_j\binom ij/\binom nj$. Nonnegative coefficients
imply $P\ge0$. We apply this also in each variable on rectangles,
subdividing as necessary. For a symmetric matrix $M$, nonnegative
coefficients of $\det(tI+M)$ imply $M\succeq0$ by reality of
the eigenvalues.

Most of the independent programs use exact integer or rational
arithmetic. The multiplier and final comparisons use enclosing
Arb intervals through \texttt{python-flint}, at $240$ and $100$
bits respectively. A test succeeds only if the interval proves
the requested inequality. These programs are separate from the
exact certificates in the Lean development. In a fresh Python
environment, from the directory containing \texttt{verify.py}, run
\begin{verbatim}
python -m pip install -r requirements.txt
python verify.py
\end{verbatim}
Assertions must remain enabled. Each program runs in a separate
process. These checks concern the finite assertions; the analytic
reductions and the uniform bounds require the accompanying proofs.

\section{The formal proof}\label{formal}

The companion development is available at
\href{https://github.com/mrklwk/sharp-strichartz-3d}{\texttt{mrklwk/sharp-strichartz-3d}}.
This account refers to commit
\href{https://github.com/mrklwk/sharp-strichartz-3d/tree/5f6e8d0bbff02d93609f4e755180a4c22d3a2c91}{\texttt{5f6e8d0bbff0}}.
The proof in the text uses an actual maximizer supplied by
Shao's theorem. The Lean development instead uses maximizers
of compact regularizations. We explain this change and identify
the formal statements corresponding to the main estimates.

\smhead{Compact regularization}
Let $\chi_n(X)=\exp(-|X|^2/(n+1))$ and
\[
 A_nf=\mathcal F^{-1}\big(\chi_n\mathcal F(\chi_nf)\big),
\]
with the Fourier convention of the introduction.
Each $A_n$ is a compact contraction and $A_nf\to f$ in $L^2$
for each fixed $f$. For compactness, the kernel of
$\chi_n\mathcal F\chi_n$ is square integrable. Strong convergence
follows by dominated convergence for the two multiplications
and unitarity of the Fourier transform.

The continuous functional $F(A_n\cdot)$ attains its maximum
on the unit ball: the ball is weakly compact and $A_n$ takes
weakly convergent sequences to norm-convergent sequences.
By homogeneity a maximum can be chosen on the unit sphere.
Let $f_n$ be such a choice. For every fixed unit vector $v$,
\[
 F(A_nv)\le F(A_nf_n)\le K.
\]
Taking limits and then the supremum over $v$ gives
$F(A_nf_n)\to K$. Since
$F(A_nf_n)\le K\|A_nf_n\|_2^{10/3}$, it follows that
$\|A_nf_n\|_2\to1$.

The inequality $(1-\chi_n)^2\le1-\chi_n^2$ bounds the
squared norm of the change under either multiplication by
its loss of squared norm. Applying this to the two factors
of $A_n$ gives $\|f_n-A_nf_n\|_2\to0$. Continuity of the
Strichartz map on bounded sets therefore gives $F(f_n)\to K$.
This argument does not require uniform convergence of $A_n$
on the unit sphere.

\smhead{The error in the variational equation}
For a unit vector $f$, define $R_f\in L^2$ by
\[
 \langle h,R_f\rangle
 =J^{-1}\int |f_\theta|^{4/3}\overline{f_\theta}h_\theta.
\]
H\"older's inequality and the definition of $K$ give
$\|R_f\|_2\le K$ and $\langle f,R_f\rangle=F(f)$. Hence
\begin{equation}\label{formal-residual}
 \|R_f-Kf\|_2^2\le2K(K-F(f)).
\end{equation}
For $f_n$, differentiation of the regularized functional gives
the exact equation
$A_n^*R_{A_nf_n}=F(A_nf_n)f_n$, with $R$ defined by the same
formula for arbitrary inputs. This is the equation used for
the Schmidt coefficient tests in the formal development.

The signed test can also be made directly with an approximate
maximizer. Before multiplication by $W^{1/3}$, its lower bound is
\[
 (T(1)-T'(1))F(f)
       +T'(1)\sqrt W\,\Re\langle h,R_f\rangle.
\]
The tangent condition at zero implies $T(1)-T'(1)\le0$.
For the parameters in the final comparisons,
$0<a\le1$, $T'(1)\le(10/3)T(1)$ and $\sqrt W\le2$.
Since $\sqrt W\langle h,f\rangle=1$, \eqref{formal-residual}
shows that, when $K-F(f)\le10^{-14}K$, this lower bound is at least
\[
 KT(1)\left(1-\frac{20}{3}\sqrt{2\cdot10^{-14}}\right)
 >.999999\,KT(1).
\]
This explains the strict margin in the parameter comparisons.
The regularized proof retains quantitative errors before taking
limits; it does not assume that $f_n$ solves the unregularized equation.

\smhead{From Gaussian overlap to the sharp constant}
In the Lean sources, \texttt{J} denotes the free spacetime
integral, so it is $\frac12(\frac35)^{3/2}F$ in our notation.
The predicate \texttt{Large} means that the squared overlap
with some unit Gaussian is greater than $191/1000$.
The global argument is recorded by \texttt{CompactOverlap}:
there are unit regularized maximizers $f_n$ with this property
for arbitrarily large $n$.

The local statement \texttt{JointTests.close} says that a
unit input with this overlap and relative deficit at most
$10^{-14}$ has value no larger than the Gaussian value.
The required tests are supplied by \texttt{polynomial\_tests}
in \texttt{SphNear.lean}. Since $F(f_n)\to K$, applying the
local statement for arbitrarily large $n$ proves $K\le1$.
The reverse inequality follows by evaluating at $G_3$.
This limiting argument is \texttt{JointTests.value\_eq}
in \texttt{SharpXI.lean}.

The proof of \texttt{CompactOverlap} is assembled in
\texttt{SharpFromTwoRows41.lean}. The principal correspondences
are listed below; all files in the table lie in \texttt{Strichartz/}.
The names identify proof locations, not additional hypotheses.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}p{.44\linewidth}p{.51\linewidth}@{}}
\toprule
Mathematical assertion & Source location\\
\midrule
Gaussian overlap implies the sharp bound
& \texttt{SphNear.lean}, \texttt{SharpXI.lean}\\
Planar stability from the two weighted forms
& \texttt{TwoRowsStability41.lean}\\
Exclusion of the two remaining global alternatives
& \texttt{SixExtraction.lean}\\
Certified time bounds, including coverage
& \texttt{RadialTimeComplete30.lean}\\
Assembly of the overlap assertion and sharp bound
& \texttt{SharpFromTwoRows41.lean}\\
Evaluation of the Gaussian
& \texttt{GaussianNorm.lean}\\
\bottomrule
\end{tabular}
\end{center}
The final file \texttt{StrichartzSharp57.lean} supplies the
low-degree and middle-degree certificates for rows 0 and 10.
Thus the matrix and polynomial inequalities occur as proved
inputs to the final theorem. The uniform estimates complete
the ranges beyond those certificates.

\smhead{The statement exposed for verification}
The file \texttt{Solution.lean} repeats the concrete definitions
of $L^2(\R^3)$, the Fourier evolution and the explicit unit Gaussian.
Its theorem \texttt{PalomarStrichartz.sharp\_three\_dimensional}
asserts the following three facts together: every input has a
measurable spacetime representative; every such representative
satisfies the sharp norm bound; and $G_3$ has norm one and
attains equality. A representative is required to agree with
the Fourier evolution in $L^2$ for almost every time.
Fubini's theorem makes the resulting spacetime norms independent
of this choice. The statement includes the zero input.

The matching file \texttt{Challenge.lean} leaves only the proof
of that theorem unspecified. It is not imported by the solution.
The final theorem has no hypotheses asserting the analytic
estimate or the finite inequalities. It does not assert a
classification of maximizers. Corollary~\ref{sphere} and the
observations in Appendix~\ref{higher} are mathematical
consequences and extensions in this paper, outside that formal statement.

\smhead{Reproduction and verification status}
The repository pins Lean~4.37.1 and Mathlib commit
\texttt{58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf}.
The build and audit commands are
\begin{verbatim}
lake exe cache get Challenge Solution
lake build +Challenge:olean +Solution:olean \
  +AuditSharp57:olean +AuditInterface:olean
\end{verbatim}
The two audit modules check that the sharp statements use only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The repository records successful local incremental builds and
audits on the pinned toolchain. These reports reuse compiled
dependencies; they are distinct from a fresh source rebuild
and independent verification of the submission.

As of January 1, 2027, the latest Palomar preflight at the cited
revision stopped after exceeding its execution deadline.
Successful independent verification and Palomar acceptance
are therefore not claimed here. The finite reproduction in
Appendix~\ref{checks} is a separate check of the numerical
inequalities, and does not replace verification of the analytic
arguments or of the complete formal development.

\section{Obstructions in higher dimensions}\label{higher}

One might try to proceed by induction, splitting off a line and
applying the result in one lower dimension. Another possibility in
dimension four is to split the variables into two planes. In the
latter case one would still have the sharp fourth moment identity
in each set of variables. We discuss two difficulties with these
approaches.

\medskip
\noindent\textit{Choosing the plane.}
For a unit vector $f\in L^2(\R^d)$ and a subspace $E$ write
$P(E)=\sum_j\lambda_j^2$ for the splitting $E\oplus E^\perp$.
As in Section~\ref{sec:schmidt}, this is the inner product of
$f\otimes f$ with its image under interchange of the $E$ variables.
In particular $P(E)=P(E^\perp)$. For a two-dimensional $E$ let
$g_j$ be the Schmidt factors on $E$ and put
\[
 M(E)=4\int_\R\int_E
 \left(\sum_j\lambda_j |e^{i\tau\Delta_E}g_j|^2\right)^2
 \dd x\dd\tau .
\]
The proof of \eqref{keyintro} gives, in every dimension,
\begin{equation}\label{everyplane}
 M(E)=\av_{\nu\in E,\ |\nu|=1}P(\R\nu).
\end{equation}
In three dimensions the quantities on the right also occur among
the $P(E')$ for planes $E'$. This is the step which allowed us to
conclude that $M(E)\le P(E)$ for a suitable plane.

\begin{proposition}\label{logexample}
For every $d\ge4$ there are radial unit vectors $f_N$, $N\ge2$,
such that for every plane $E$,
\[
 P(E)\asymp_d \frac1N,\qquad M(E)\asymp_d\frac{\log N}{N}.
\]
\end{proposition}
\begin{proof}
In the Bargmann representation take $f_N$ to be the normalization of
$(Z_1^2+\cdots+Z_d^2)^N$. This is radial since the representation
commutes with real rotations. In $a$ variables the squared norm of
the $j$th power of this quadratic form is $4^j j!(a/2)_j$.
Indeed, expanding the power reduces this identity to the coefficient
of $x^j$ in $(\sum_{k\ge0}\binom{2k}k x^k)^a$.
In an $a+(d-a)$ splitting the binomial expansion is already a
Schmidt expansion, since distinct homogeneous degrees are orthogonal
in both factors. Thus the squared coefficients are
\[
 \lambda_j^{(a)}
 =\frac{(a/2)_j}{j!}\frac{((d-a)/2)_{N-j}}{(N-j)!}
     \frac{N!}{(d/2)_N},\qquad 0\le j\le N .
\]
For $a=2$ the largest is $O_d(N^{-1})$, so the sum of their squares
is comparable to $N^{-1}$. For $a=1$ we have
\[
 (\lambda_j^{(1)})^2\asymp_d
 \frac{(N-j+1)^{d-3}}{(j+1)(N+1)^{d-2}},
\]
using $(b)_j/j!\asymp_b(j+1)^{b-1}$ for fixed $b>0$.
The sum over $j\le N/2$ gives the logarithm and the rest is
$O_d(N^{-1})$. Apply \eqref{everyplane}.
\end{proof}

Already for $d=4$ and $N=1$ the squared Schmidt coefficients are
$1/2,1/2$ for two planes and $1/4,3/4$ for a line and its
orthogonal complement. Thus $P(E)=1/2$ and $M(E)=5/8$.
The example shows that one cannot obtain even $M(E)\lesssim_d P(E)$
for general inputs by choosing the plane more carefully. An argument
using an additional property of maximizers could still be possible.

If we instead split off a line, averaging the interchanges of lines
in its orthogonal complement averages reflections in $\R^{d-1}$.
This average no longer projects onto radial functions of the
difference variable. For example it acts on linear functions by
$1-2/(d-1)$, as follows by averaging $x-2(x\cdot\nu)\nu$.
Also, for two inputs on $\R^{d-1}$, the polar measure at fixed
relative energy has an extra factor $|r|^{d-3}$, where $r$ is the
relative frequency. The projection formula \eqref{eq:cross} used
both the dimension of the relative space and the exponent four.

\medskip
\noindent\textit{The cubic term.}
There is a separate difficulty in the argument at a closest
Gaussian. For this discussion set
\[
 \mathcal T_d h=h_\theta/G_d,\qquad
 d\mu_d=\frac{G_d^{p_d}\dd X}{\int G_d^{p_d}}\frac{\dd\theta}{2\pi}.
\]
On finite sums of Hermite tensors define $\mathcal M_d$ by
\[
 \ip{\mathcal M_d(f\otimes g)}h
 =\int(\mathcal T_d f)(\mathcal T_d g)
                 \overline{\mathcal T_d h}\dd\mu_d .
\]
Addition of degrees makes the output a finite Hermite sum.
In Section~\ref{sec:ga} we bounded this map on the Hilbert tensor
product in dimension three. This permitted us to estimate all the
large degrees at once.

\begin{proposition}\label{tensorfail}
For $d\ge4$ there is no constant $A_d$ for which
\[
 \|\mathcal M_d H\|_{L^2(\R^d)}
       \le A_d\|H\|_{L^2(\R^{2d})}
\]
for all finite Hermite sums $H$. The same holds if one omits any
fixed number of initial Hermite degrees in each variable.
\end{proposition}
\begin{proof}
Let $h_\xi(X)=e^{iX\cdot\xi}G_d(X)$. The generating function for
the Hermite polynomials gives
\begin{equation}\label{packet}
 \mathcal T_d h_\xi
 =\exp\left(i e^{-i\theta}X\cdot\xi+
                 (e^{-2i\theta}-1)|\xi|^2/4\right).
\end{equation}
For fixed $\xi$ the partial sums are bounded by
$\exp(C_\xi(1+|X|))$, by expanding the exponential in powers of
$e^{-i\theta}$. Thus any proposed bound passes to finite sums of
these tensors and tests by dominated convergence.
If $\xi+\eta=\zeta$ and $\xi\cdot\eta=0$, then
\[
 (\mathcal T_d h_\xi)(\mathcal T_d h_\eta)=\mathcal T_d h_\zeta .
\]
For $|\zeta|=R\ge2$ the possible $\xi$ lie on the sphere of
diameter $[0,\zeta]$. Choose a maximal $1$-separated subset
$\Lambda$ of the portion where $|\xi|,|\zeta-\xi|\ge R/4$.
By comparison of surface measures $|\Lambda|\asymp_d R^{d-1}$.
Set
\[
 H=\sum_{\xi\in\Lambda} h_\xi\otimes h_{\zeta-\xi}.
\]
The inner product of two summands is
$\exp(-|\xi-\xi'|^2/2)$. Separation bounds the row sums by a
constant depending only on $d$, so $\|H\|_2^2\lesssim_d|\Lambda|$.
On the other hand, with $q=2/p_d$, Gaussian integration gives
\[
 \ip{\mathcal M_d H}{h_\zeta}
 =|\Lambda|\int|\mathcal T_d h_\zeta|^2\dd\mu_d
 =|\Lambda|\av_\theta e^{-(1-q)R^2\sin^2\theta}
 \gtrsim_d |\Lambda|/R .
\]
Consequently $A_d\gtrsim_d R^{(d-3)/2}$.

For the last assertion, the projection of each input onto the
first $L$ degrees has norm $O_{d,L}((1+R)^L e^{-R^2/64})$ by
\eqref{packet}. If one factor lies in these degrees, the trilinear
form is bounded by a constant times the product of the three norms.
Indeed the corresponding polynomial times $G_d^{p_d-2}$ is bounded
and one uses spatial Cauchy--Schwarz on the other two factors.
Thus removing these degrees changes the pairing by $o(1)$.
Orthogonal projection only decreases the tensor norm.
\end{proof}

For $d=4$ one has $p_d=3$. H\"older's inequality and the ordinary
Strichartz estimate give a bound for the trilinear form on three
individual inputs. Proposition~\ref{tensorfail} shows exactly what
is lost in passing to general tensors. There is also a change in the
scalar test \eqref{eq:signed}. With $p=p_d$ its polynomial in powers
of $y$ is
\[
 T_p(y)=y^{p-2}\big(1-2ay+(a^2+\beta)y^2\big).
\]
Evaluating the tangent at $1$ at the point $y=0$ gives the necessary condition
\[
 (p-1)(a^2+\beta)\ge3-p+2a(p-2).
\]
At $p=3$ one needs $\beta\ge a-a^2$. At equality the remainder
above the tangent is $ay(y-1)^2$. In particular the choice
$a=.15$, $\beta=.0405$ in Section~\ref{sec:schmidt} already fails
at zero in dimension four.

In dimensions $d\ge5$ even the bound on individual inputs fails.
Here is a short verification. Take $f=g=h_\xi$, $h=h_{2q\xi}$ in
\eqref{packet}, put $t=|\xi|^2$ and integrate first in space.
The trilinear form becomes
\[
 e^{(q^2-1/2)t}F(t),\qquad
 F(t)=\av_\theta\exp(-At e^{-2i\theta}+Bt e^{2i\theta})
     =\sum_{j\ge0}\frac{(-AB)^j t^{2j}}{(j!)^2},
\]
where $A=q-1/2$, $B=q^2(1-q)$. Since $q=d/(d+2)>1/\sqrt2$,
a uniform bound would imply exponential decay of $F$.
Its Laplace transform $L(z)$ would then be holomorphic in a
half-plane containing the imaginary axis. For large positive $z$,
termwise integration and the binomial theorem give
$(z^2+4AB)L(z)^2=1$. Analytic continuation to $z=2i\sqrt{AB}$
gives a contradiction.

In particular, in dimension four it is natural to try to use
the equation for the maximizer already in the choice of the plane,
and to retain the product structure in the estimate of the cubic
term. The two propositions above leave both possibilities open.

\end{document}